\documentclass[11pt]{amsart}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{amsthm}
\usepackage{enumerate}
\usepackage[mathscr]{eucal}
\usepackage{graphicx}
\usepackage[bookmarksnumbered, bookmarksopen, colorlinks, citecolor=blue, linkcolor=blue, urlcolor=blue]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{thma}{Theorem A}
\theoremstyle{definition}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\def\R{{\mathbb R}}
\def\Z{{\mathbb Z}}
\def\C{{\mathbb C}}

\def\F{{\mathcal F}}
\def\A{{\mathcal A}}
\def\Q{{\mathcal Q}}
\def\wh{\widehat}

\def\Coi{{C^\infty_0}}

\def\supp{{\text{\rm supp}}}

\def\inn#1#2{\langle#1,#2\rangle}
\def\lc{\lesssim}
\def\gc{\gtrsim}

\def\eps{\varepsilon}
            
\def\si{\sigma}

\newcommand{\Be}{\begin{equation}}
\newcommand{\Ee}{\end{equation}}
\newcommand{\Bes}{\begin{equation*}}
\newcommand{\Ees}{\end{equation*}}
\newcommand{\Bsp}{\begin{split}}
\newcommand{\Esp}{\end{split}}
\newcommand{\Bm}{\begin{multline}}
\newcommand{\Em}{\end{multline}}
\newcommand{\Benu}{\begin{enumerate}}
\newcommand{\Eenu}{\end{enumerate}}

\newcommand{\Y}{\mathcal Y}
\newcommand{\RR}{\mathcal R}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\II}{\mathcal I}
\newcommand{\BB}{\mathcal B}
\newcommand{\wt}{\widetilde}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\lgp}{\mathfrak l}
\newcommand{\cell}{\mathrm{cell}}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\qc}{q_{\mathrm c}}
\newcommand{\AB}{\mathfrak B}
\hypersetup{pdftitle={Radial Fourier multipliers on a fixed annulus}}
\begin{document}

\title[Radial Fourier multipliers]{Radial Fourier multipliers on a fixed annulus}

\author[]{Xudong Lai}
\address{Xudong Lai:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China;
Zhengzhou Advanced Research Institute\\
Harbin Institute of Technology\\
Zhengzhou
450000\\
China}

\email{xudonglai@hit.edu.cn\ xudonglai@mail.bnu.edu.cn}


\date{December 17, 2026.}

\begin{abstract}
Let $K$ be radial on $\R^d$ with Fourier support in a fixed
annulus. For $d\ge3$ and $1<p<2d/(d+1)$ we prove that the
operator norm of convolution with $K$ on $L_p(\R^d)$ is equivalent
to $\|K\|_p$. We combine critical local smoothing for the wave
equation and the reverse square function estimate for the cone
with an iterated density decomposition. In dimension three we
count interactions of each radius scale with all larger scales
simultaneously.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $0<a<b<\infty$ and $A=\{\xi\in\R^d:a\le|\xi|\le b\}$. For a
radial multiplier $m$ supported in $A$, put $K=\F^{-1}m$ and
$T_m f=K*f$. Throughout the paper we write
\[
 s=\frac{d-1}{2},\qquad
 \pc=\frac{2d}{d+1},\qquad
 \qc=\pc'=\frac{2d}{d-1}.
\]
Here $1/p+1/p'=1$. The question in \cite{Cladek,HNS} is whether
\Be\label{aim}
 \|K*f\|_p\le C_{d,p,a,b}\|K\|_p\|f\|_p
\Ee
holds for every radial $K\in L_p(\R^d)$ with $\supp\wh K\subset A$
when $d\ge2$ and $1<p<\pc$. We prove this for $d\ge3$.

Testing on $f=\F^{-1}\chi$, where
$\chi\in\Coi(\R^d\setminus\{0\})$ equals one near $A$, gives the
reverse bound for the operator norm. For $p=1$ the upper bound
follows from Young's inequality. The exponent $\pc$ arises from
the decay of the Fourier transform of surface measure. For
$K(x)=k(|x|)$ and $\xi\in A$ we have
\[
 |\wh K(\xi)|\lc\int_0^\infty |k(r)|(1+r)^{-s}r^{d-1}\dd r .
\]
Since $(1+r)^{-s}$ belongs to $L_{p'}(\R_+,r^{d-1}\dd r)$
precisely for $p<\pc$, H\"older's inequality gives
$\|T_m\|_{L_2\to L_2}\lc\|K\|_p$ in this range.

Garrig\'os and Seeger \cite{GS} studied the corresponding problem
on the subspace of radial functions. In high dimensions Heo,
Nazarov and Seeger \cite{HNS} characterized radial multipliers
for a range of $p$ by decomposing sums of spherical measures
according to the density of their parameters. Cladek \cite{Cladek}
used the product structure of the coefficients in dimensions
three and four. We combine these ideas by tracking the cost of
completing subsets of center-radius pairs to Cartesian products.

For a smooth function $\chi$ with compact support in
$\R^d\setminus\{0\}$, let
\[
 P_\chi f=\F^{-1}[\chi\wh f],\qquad
 \BB(H,f)=P_\chi(H*f).
\]
The projection $P_\chi$ lets us decompose $H$ in physical space
without restricting the Fourier support of each piece.
The argument in this paper uses two known estimates, both valid in every spatial
dimension $d\ge2$. The critical local smoothing estimate \eqref{LS}
follows by rescaling the annular estimate proved by
OpenAI~\cite[Theorem~1.2]{wave}. Wang~\cite[Theorem~1.2]{Wang}
gives a detailed account of the same proof.
Temur~\cite[Theorem~1, (1.2)]{Temur} derives the reverse square
function estimate \eqref{RS} for the cone from the critical
annular estimate and the auxiliary energy results of
\cite[Sections~2--5 and Appendix~A]{wave}. We recall both
estimates in Section~\ref{sec:wave} in the normalization used here.

\begin{thma}
Let $d\ge3$ and $1<p<2d/(d+1)$. Then
\[
   \|\BB(H,f)\|_p\lc_{p,d,\chi}\|H\|_p\|f\|_p
\]
for every radial $H\in L_p(\R^d)$ and every $f\in L_p(\R^d)$.
Consequently, for radial multipliers supported in $A$,
$\|T_m\|_{L_p\to L_p}\asymp\|\F^{-1}m\|_p$.
\end{thma}

We first define $\BB$ on bounded functions of compact support
and then extend it by continuity. Theorem~\ref{thm:full} gives
a measure version of Theorem~A. In Section~\ref{sec:density} we
reduce it to an estimate for sums of translates of smoothed
spherical measures. We group the pairs of centers and radii by
the size of their coefficients and by their density in parameter
space.

The local smoothing estimate gives a bound at $\pc$ on each
radius scale. To sum over all scales, we approximate a large
sphere near a fixed parameter by a translate in one real
variable. In Section~\ref{sec:cone} we use \eqref{RS} to preserve
the local $L_{\pc}$ bound under successive angular cutoffs. At
each step of the iteration in Section~\ref{sec:iterate} we bound
one part in $L_2$ and use the local estimate and the size of the
support to bound the other part in $L_1$. The recurrence
\eqref{recursion} determines the exponent in Theorem~A.

In dimension three the elementary counting bound for a fixed
large sphere gives the same estimate at every smaller radius
scale. In Sections~\ref{sec:three} and~\ref{sec:far} we fix the
smaller scale and count nearly tangent pairs over all sufficiently
large scales together. Section~\ref{sec:physical} combines these
bounds with the local estimates on returning to spherical measures.
In Section~\ref{sec:full-proof} we choose the scales of the
iteration according to the level in the distribution function
and sum over the coefficient sizes and densities.

Finally, Section~\ref{sec:dense} gives a sufficient condition for
\eqref{aim} in terms of the $L_{\pc}$ norms of $K$ on dyadic
shells. This argument uses \eqref{LS} and applies also in the
plane.

\medskip
\noindent\textbf{Notation.}
We write $X\lc Y$ if $X\le CY$ for a constant $C$ independent of
the finite sets, the coefficients and the scales occurring in the
proof. We write $X\asymp Y$ if $X\lc Y$ and $Y\lc X$.
The value of $C$ may change from line to line. The notation $\#E$
stands for the cardinality of $E$, and $|E|$ for its Lebesgue measure.
We write $\lgp(v)=1+\log(2+v)$ for $v\ge0$. A dyadic number is a
power of two. All dyadic cubes are half open. We denote surface
measure on $rS^{d-1}$ by $\si_r$, with $\si=\si_1$.
We call a set $1$-separated if any two distinct points of the
set are at distance at least one. We use the Fourier transform
\[
 \wh f(\xi)=\int_{\R^d} f(x)e^{-2\pi i\inn{x}{\xi}}\dd x .
\]

\section{Wave estimates and spherical measures}\label{sec:wave}

\subsection{Critical local smoothing}
For $d\ge2$ define the half-wave propagators by
\[
 \mathcal W_\pm(t)g=\F^{-1}
       \big[e^{\pm2\pi i t|\xi|}\wh g(\xi)\big].
\]
For $R\ge2$ and a smooth cutoff $\chi_0$ supported in a fixed
compact annulus, the critical annular estimate
\cite[Theorem~1.2]{wave}, also proved in
\cite[Theorem~1.2]{Wang}, gives
\begin{equation*}\tag{LS}\label{LS}
 \|\mathcal W_\pm(t)P_{\chi_0}g\|_{L_{\qc}(\R^d\times[R,2R])}
 \lc R^{1/\qc}\lgp(R)^{2/\qc}\|g\|_{\qc}.
\end{equation*}
To obtain \eqref{LS}, apply the estimate on $[1,2]$ at frequency
$R$ to $g_R(X)=g(RX)$. With the Fourier convention of
\cite{wave,Wang}, the frequency variable for $g_R$ is
$\eta=2\pi R\xi$. Thus $\varphi(\eta/R)=\chi_0(\xi)$ for
$\varphi(\zeta)=\chi_0(\zeta/(2\pi))$, and the phase
$\inn{X}{\eta}-T|\eta|$ becomes $2\pi(\inn{x}{\xi}-t|\xi|)$
under the change of variables $x=RX$, $t=RT$. This contributes a factor
$R^{(d+1)/\qc}$ to the spacetime norm. Since
$\|g_R\|_{\qc}=R^{-d/\qc}\|g\|_{\qc}$, this leaves the factor
$R^{1/\qc}$ in \eqref{LS}. The logarithmic loss is the same up
to a constant since $\log(2+R)\asymp\lgp(R)$. To obtain the
estimate for the opposite sign, apply the first one to
$\overline g$ with cutoff $\overline{\chi_0(-\cdot)}$ and take
complex conjugates.

\subsection{The reverse square function estimate for the cone}
Write $q=\qc$ and $p_0=\pc$.
Let $D\ge2$ and let $\Theta_D$ be a maximal $D^{-1}$-separated
subset of $S^{d-1}$. For fixed $0<c<C$ let $f_\theta$ be Schwartz
functions on $\R^{d+1}$ with Fourier supports in
\[
 \{(\xi,\rho):c\le|\xi|\le C,\quad
   |\xi/|\xi|-\theta|\le C/D,\quad
   |\rho-|\xi||\le C/D^2\}.
\]
Taking $n=d$ and $R=D^2$ in \cite[Theorem~1, (1.2)]{Temur} gives
\begin{equation*}\tag{RS}\label{RS}
 \left\|\sum_{\theta\in\Theta_D}f_\theta\right\|_q
 \lc \lgp(D)^{5/q}
       \left\|\left(\sum_{\theta\in\Theta_D}|f_\theta|^2\right)^{1/2}
       \right\|_q .
\end{equation*}
With this choice, Temur's exponent $p_n$ equals $q$, the sectors
have angular width $R^{-1/2}=D^{-1}$ and thickness $R^{-1}=D^{-2}$,
and $\log(2R)\asymp\lgp(D)$. The theorem allows fixed radial bands
and fixed enlargements of the sectors. The estimate applies to
arbitrary Schwartz functions with the indicated Fourier supports
and is unchanged under $(\xi,\rho)\mapsto(-\xi,-\rho)$. Any fixed
power of $\lgp(D)$ would suffice for our argument.

\subsection{The Fourier transform of spherical measure}
We use the following expansion both for the wave estimate on
one shell and for the local estimate in Section~\ref{sec:cone}.

\begin{lemma}\label{lem:bessel}
There exist two smooth functions $b_\pm$ on $(0,\infty)$ such that,
for $\rho=|\xi|>0$,
\Be\label{bessel}
 \wh{\si_r}(\xi)=r^s\rho^{-s}
 \sum_{\pm} e^{\pm2\pi i r\rho}b_\pm(r\rho).
\Ee
For every integer $j\ge0$ we have
$|b_\pm^{(j)}(v)|\le C_j v^{-j}$. Moreover
$b_\pm(v)=b_{\pm,0}+O(v^{-1})$ for $v\ge1$, with
$b_{\pm,0}\ne0$.
\end{lemma}

\begin{proof}
By scaling it suffices to consider $r=1$. Integration on the sphere
gives
\[
 B_0(v):=\wh\si(ve_1)=|S^{d-2}|
 \int_{-1}^1 e^{-2\pi i v u}(1-u^2)^{s-1}\dd u .
\]
Choose a smooth partition of unity near the two endpoints and in
the interior. The interior integral and all its derivatives decay
faster than every negative power of $v$ by integration by parts.
At $u=1$ put $w=1-u$. After removing $e^{-2\pi i v}$, the integral
has the form
\[
 \int_0^\infty e^{2\pi i vw}w^{s-1}a(w)\dd w,
\]
where $a$ is smooth up to zero, compactly supported, and $a(0)\ne0$.
Write $a(w)=a(0)e^{-w}+w a_1(w)$. Here $a_1$ is smooth on
$[0,\infty)$ and decreases rapidly at infinity, as do all its
derivatives. The first term gives
$a(0)\Gamma(s)(1-2\pi i v)^{-s}$. For $v\ge1$ the $j$th derivative
of the remaining integral is $O_j(v^{-s-1-j})$. Indeed, on
$w\le2/v$ this follows by integrating $w^{s+j}$, and on a smooth
dyadic piece $w\asymp D\ge1/v$, $N$ integrations by parts give
$C_{j,N}D^{s+1+j}(vD)^{-N}$. Summing with $N>s+1+j$ proves the
assertion. The endpoint $-1$ is treated in the same way, with the
opposite sign. Attach the interior integral to either endpoint and
multiply the two amplitudes by $v^s$. This proves the assertions
for $v\ge1$. For $0<v\le1$ we can use
$v^s e^{-2\pi iv}B_0(v)$ as the positive amplitude and zero as the
negative one. A smooth partition on $1\le v\le2$ joins the two
representations.
\end{proof}

\subsection{A single shell}
We first apply \eqref{LS} to a radial kernel supported on a
single dyadic shell.

\begin{lemma}\label{lem:wave-shell}
Let $d\ge2$ and let $H$ be radial and supported
in $\{x:R\le|x|<2R\}$, $R\ge1$. Then
\Be\label{wave-shell}
 \|\BB(H,f)\|_{\pc}
 \lc\lgp(R)^{2/\qc}\|H\|_{\pc}\|f\|_{\pc}.
\Ee
\end{lemma}

\begin{proof}
For bounded $R$ use Young's inequality. For $R\ge2$ write
$H(x)=h(|x|)$ and insert \eqref{bessel} in
$\chi(\xi)\int_R^{2R} h(r)\wh{\si_r}(\xi)\dd r$.
For each sign expand
$\chi(\xi)|\xi|^{-s}b_\pm(r|\xi|)$ in a Fourier series on a fixed
cube of side $A_1$ containing $\supp\chi$ in its interior.
Multiply the series by a smooth annular cutoff $\chi_0$ equal to
one on $\supp\chi$ and supported in that cube.
By Lemma~\ref{lem:bessel} the coefficients $c_n(r)$ are bounded
by $C_N(1+|n|)^{-N}$ for all $N$, uniformly in $r$. A factor
$e^{2\pi i\inn{n}{\xi}/A_1}$ merely translates the convolution kernel.

Consider one term of the adjoint applied to $g\in L_{\qc}$.
Apply H\"older's inequality in $r$ at each $x$, integrate in $x$
and use \eqref{LS}. The resulting $L_{\qc}$ norm is at most
\[
 C_N(1+|n|)^{-N}\|r^s h(r)\|_{L_{\pc}([R,2R])}
    R^{1/\qc}\lgp(R)^{2/\qc}\|g\|_{\qc}.
\]
Since $s+1/\qc=(d-1)/\pc$, the powers of $R$ cancel on replacing
the first norm by the radial $L_{\pc}$ norm of $H$. Sum over
$n\in\Z^d$ with $N>d$ and use duality.
\end{proof}

\section{Reduction to sums of spherical measures}\label{sec:density}

\subsection{The measure estimate}
For a complex Borel measure $\mu$ of locally finite variation put
\[
 C_\nu=\nu+[0,1)^d,\qquad
 \|\mu\|_{\cell,p}=\left(\sum_{\nu\in\Z^d}|\mu|(C_\nu)^p\right)^{1/p}.
\]
Here $|\mu|$ denotes the total variation of $\mu$.

\begin{theorem}\label{thm:full}
Let $d\ge3$ and
$1<p<2d/(d+1)$. Then for every smooth annular cutoff $\chi$,
every radial $H\in L_p(\R^d)$ and every complex measure $\mu$ with
finite cell norm, we have
\Be\label{full}
 \|P_\chi(H*\mu)\|_p\lc_{d,p,\chi}\|H\|_p\|\mu\|_{\cell,p}.
\Ee
In particular, \eqref{aim} holds for every $f\in L_p(\R^d)$.
\end{theorem}

For $\mu$ of finite cell norm the left side of \eqref{full} is
defined by taking a limit over finite unions of cells. For
$\mu=f\dd x$, H\"older's inequality on each cell gives
$\|f\dd x\|_{\cell,p}\le\|f\|_p$. Thus \eqref{full} implies the
bilinear estimate in Theorem~A. If $\chi=1$ on a neighborhood
of $A$, then $P_\chi K=K$ in the sense of distributions and in
$L_p$. On Schwartz functions the resulting operator agrees with
$T_m$. This gives \eqref{aim} and, by the test function in
Section~\ref{sec:intro}, the norm equivalence.

\subsection{The discrete inequality}\label{sec:sampling}
It suffices to prove \eqref{full} for smooth radial annular
cutoffs. Indeed, given $\chi$, first apply the estimate with
a radial cutoff equal to one on $\supp\chi$ and then apply
$P_\chi$, which has an integrable kernel. Fix such a radial
$\chi$ and put
\[
 F_P^\chi(x)=(\check\chi*\si_r)(x-y),\qquad P=(y,r).
\]
Let $\Y\subset\R^d$ and $\RR\subset[1,\infty)$ be finite
$1$-separated sets. For $d\ge3$ and $1<p<\pc$ we shall prove
\Be\label{discrete}
 \left\|\sum_{y\in\Y,\ r\in\RR}g(y)h(r) F_{(y,r)}^\chi\right\|_p
 \lc\left(\sum_{y,r}|g(y)h(r)|^p r^{d-1}\right)^{1/p}.
\Ee
The constant is independent of the two sets. In fact, we may
replace $g(y)h(r)$ on the left by any coefficients of modulus
at most $|g(y)h(r)|$.

We show how \eqref{discrete} implies \eqref{full}. Initially take
$H(x)=h(|x|)$ bounded and compactly supported and restrict $\mu$ to
a finite union of cells. For $x\in C_\lambda$ the Schwartz bound
for $\check\chi$ gives
\[
 |(\check\chi*\mu)(x)|
 \lc \sum_{\nu\in\Z^d}(1+|\lambda-\nu|)^{-d-1}|\mu|(C_\nu).
\]
By the discrete Young inequality,
$\|\check\chi*\mu\|_p\lc\|\mu\|_{\cell,p}$. Since the part of
$H$ on $|x|<1$ has $L_1$ norm at most $C\|H\|_p$, Young's
inequality proves \eqref{full} for that part.

For the other part polar coordinates give
\[
 P_\chi\big((H\one_{\{|x|\ge1\}})*\mu\big)(x)
 =\int_1^\infty h(r)\int F_{(y,r)}^\chi(x)\dd\mu(y)\dd r .
\]
Color the cells by the coordinate residues of their indices modulo
three. Different cells of one color have distance at least two.
Write $\dd\mu=\omega\dd|\mu|$ with $|\omega|=1$ almost everywhere.
In each cell of positive mass $m_\nu=|\mu|(C_\nu)$ choose a point
$y_\nu$ independently with law $|\mu||_{C_\nu}/m_\nu$.
The inner integral over the cells of one color is the expectation of
$\sum_\nu m_\nu\omega(y_\nu)F_{(y_\nu,r)}^\chi(x)$, with the
sum over those cells. The sampled centers are $1$-separated.

Write $r=l+w$ with $l\ge1$ an integer and $0\le w<1$. For each
choice of the points and each $w$ the radii are separated. By
Minkowski's inequality for the expectation and for $w$, followed
by \eqref{discrete}, the contribution of one color is bounded by
\[
 C\left(\sum_\nu m_\nu^p\right)^{1/p}
 \int_0^1\left(\sum_{l\ge1}|h(l+w)|^p(l+w)^{d-1}\right)^{1/p}
       \dd w
 \lc \|\mu\|_{\cell,p}\|H\|_p .
\]
The last step is H\"older's inequality on the unit interval.
Summing over the colors proves \eqref{full} for these $H$ and
$\mu$. Approximate a general radial $H$ in $L_p$ by bounded radial
functions of compact support. For a finite measure the limit is
$P_\chi(H*\mu)$, since $P_\chi$ is bounded on $L_p$ and
$\|(H-H_1)*\mu\|_p\le\|H-H_1\|_p|\mu|(\R^d)$. Finally exhaust
$\Z^d$ by finite sets of cells. The tails of the cell norm tend
to zero, so the limit is independent of the exhaustion.

\subsection{Coefficient sizes and density}
For dyadic $L\ge1$ let
$\RR_L=\RR\cap[L,2L)$ and
\[
 E_L^i=\{(y,r)\in\Y\times\RR_L:2^i\le|g(y)h(r)|<2^{i+1}\}.
\]
Fix an integer $j$, omit zero coefficients and put
$\wt E_L=\bigcup_{|i-j|\le3}E_L^i$. For each $P\in E_L^j$ form
the number
\[
 \sup_{B\ni P,\ 1\le\operatorname{rad}(B)\le L}
       \frac{\#(\wt E_L\cap B)}{\operatorname{rad}(B)} .
\]
Here $B$ ranges over balls in $\R^{d+1}$ and need not be centered
at $P$. The supremum is at least one. For $u=1,2,4,\ldots$ denote
by $S_L=S_{L,j,u}$ the set of $P$ for which this number belongs
to $[u,2u)$. Thus
\Be\label{density}
 B\cap S_L\ne\varnothing,\quad 1\le D=\operatorname{rad}(B)\le L
 \quad\Longrightarrow\quad \#(\wt E_L\cap B)\le 2uD .
\Ee
In particular, a spatial ball of radius $D\ge L$ contains, with
all the radii of $\RR_L$ included, at most $C uL(D/L)^d$ points
of $S_L$. To see this, cover the product of the ball and $[L,2L)$
by $O((D/L)^d)$ parameter balls of radius $L$, keeping only the
balls meeting $S_L$.

Put $\tau=1/10$ and define, for a box $Q\subset\R^{d+1}$,
\Be\label{weights}
 \begin{split}
 W_L(Q)&=\sum_{i\ge j-3}2^{\tau(i-j)}\#(E_L^i\cap Q),
 \qquad W_L=W_L(\R^{d+1}),\\
 M_L&=L^{2s}W_L,\qquad M_j^{\rm tot}=\sum_L M_L .
 \end{split}
\Ee
We abbreviate $M_j^{\rm tot}$ to $M$ when $j$ is fixed.
The weights in \eqref{weights} are kept unchanged whenever we take
subsets of $S_L$.
Since $\tau<p$, counting the contribution of each pair gives
\Be\label{height-count}
 \sum_j 2^{jp}M_j^{\rm tot}
 \lc_p \sum_{y,r}|g(y)h(r)|^p r^{d-1}.
\Ee
Indeed a pair in $E_L^i$ contributes at most
$L^{d-1}\sum_{j\le i+3}2^{jp+\tau(i-j)}
\lc_p L^{d-1}2^{ip}$.

For each $P\in S_L$ choose a ball containing $P$ of radius
$H\in[1,L]$ which contains at least $uH/2$ points of $\wt E_L$.
Select disjoint balls in decreasing order of radius. The triples
of the selected balls cover $S_L$, since each discarded ball
meets a selected ball of at least its radius. At each scale
we therefore have a family $\mathcal D_L$ such that
\Be\label{covering-balls}
 S_L\subset\bigcup_{B\in\mathcal D_L}3B,\qquad
 \sum_{B\in\mathcal D_L}\operatorname{rad}(B)
 \le 2\#\wt E_L/u\lc W_L/u .
\Ee
We will use this covering to estimate small values of the sum
in Section~\ref{sec:full-proof}.

\section{Angular cutoffs in the cone estimate}\label{sec:cone}

Throughout the proof of Theorem~\ref{thm:full} we take $d\ge3$
and use $p_0=\pc$ and $q=\qc$.

We describe the idea of the proof. A large sphere in coordinates
about a nearby center is described, up to a small error, by a
translate in one real variable. The amount of the translation is
the projection of the parameter $P=(y,r)$ onto $(\omega,1)$.
After restricting $\omega$ to a cap, the natural distances between
parameters in these coordinates are different in the radial,
tangential and normal directions. We shall use the density
decomposition several times in these coordinates. At each step we
keep an $L_2$ estimate for the part of low density. We estimate
the $L_1$ norm of the other part by the size of its support and
a local $L_{p_0}$ estimate. The latter estimate must still hold
after all the preceding choices have been made. This is the role
of \eqref{RS}.

\subsection{A local estimate on the space of parameters}
For $P=(y,r)\in\R^d\times\R$ and $\omega\in S^{d-1}$ put
\[
 \pi_\omega(P)=r+\inn{y}{\omega}.
\]
For a Schwartz function $\phi$ on $\R$ with $\wh\phi$ supported
in a compact subset of $\R\setminus\{0\}$ define
\[
 \mathcal E_\phi g(P)=
 \int_{S^{d-1}}(\phi*_t g)(\omega,\pi_\omega(P))\dd\si(\omega).
\]
We use $\dd\si(\omega)\dd t$ on $S^{d-1}\times\R$. In this part
of the proof $r$ is allowed to be any real number.

\begin{lemma}\label{lem:flat-extension}
For $Z\ge2$ and every $P_0\in\R^{d+1}$,
\Be\label{flat-extension}
 \|\mathcal E_\phi g\|_{L_q(B(P_0,Z))}
 \lc_\phi \lgp(Z)^{2/q}\|g\|_{L_q(S^{d-1}\times\R)} .
\Ee
\end{lemma}

\begin{proof}
We may take $P_0=0$ since translating $P$ translates the second
variable of $g$ by $\pi_\omega(P_0)$, an isometry for each
$\omega$. Split the Fourier support of $\phi$ into its positive
and negative parts. By conjugation we need only the positive
part. We may assume $g$ is supported where $|t|\le 5Z$. Indeed
$|\pi_\omega(P)|\le2Z$ in the ball, so by H\"older's inequality
and the rapid decay of $\phi$ the omitted part is bounded there
by $C_N Z^{-N}\|g\|_q$ for any $N$.

Set $R=(100Z)^{4d+10}$ and
$f(x)=g(x/|x|,|x|-R)$. Then
$\|f\|_q\lc R^{(d-1)/q}\|g\|_q$. We claim that there exists a
fixed smooth radial annular multiplier $\eta$ such that for
$|(y,r)|\le Z$,
\Be\label{transplant}
 R^{-s}\mathcal W_+(R+r)P_\eta f(y)
 =\mathcal E_\phi g(y,r)+O_\phi(Z^3/R)\|g\|_q .
\Ee
In fact the convolution kernel of $\mathcal W_+(T)P_\eta$ is
\[
 \int_0^\infty e^{2\pi i T\rho}
       \eta(\rho e_1) B_0(|x|\rho)\rho^{d-1}\dd\rho .
\]
For $T,|x|\in[R/2,2R]$ Lemma~\ref{lem:bessel} shows that this
equals $|x|^{-s}\phi(T-|x|)+O(R^{-s-1})$ if we take
$\eta(\rho e_1)=\wh\phi(\rho)/(b_{-,0}\rho^s)$ for $\rho>0$.
The term with $T+|x|$ is rapidly decreasing by integration by
parts, and the symbol errors are $O(R^{-1})$ after removing
$|x|^{-s}$. In the convolution write $x=(R+t)\omega$ and use
\[
 |(R+t)\omega-y|=R+t-\inn{y}{\omega}+O(Z^2/R).
\]
The product of $R^{-s}$, the leading kernel factor and the
Jacobian $(R+t)^{d-1}$ is $1+O(Z/R)$. The mean value theorem
and $\int |g|\dd t\dd\si\lc Z^{1/p_0}\|g\|_q$ give
\eqref{transplant}. The error is harmless in $L_q(B(0,Z))$.
Apply \eqref{LS} on $[R/2,R]$ and $[R,2R]$. The power of $R$
in the resulting bound is $-s+1/q+(d-1)/q=0$. Also
$\lgp(R)\lc_d\lgp(Z)$. This proves the lemma.
\end{proof}

\subsection{Successive angular cutoffs}
For each $D$ choose a nonnegative smooth partition of unity
$\{\lambda_{D,\theta}\}_{\theta\in\Theta_D}$ on $S^{d-1}$,
subordinate to the caps $|\omega-\theta|\le2/D$. We may take
the derivatives of order $j$ to be bounded by $C_j D^j$, by
normalizing the sum of dilates of a fixed bump. Define the
invertible linear map
\Be\label{parabolic}
 \mathcal L_{D,\theta}(y,r)=
 \left(r+\inn{y}{\theta},\
 \frac{y-\inn{y}{\theta}\theta}{D},\
 \frac{\inn{y}{\theta}}{D^2}\right)
       \in\R\times\theta^\perp\times\R .
\Ee
We identify $\theta^\perp$ isometrically with $\R^{d-1}$.
If $\omega=\omega_\theta(v)=\theta\sqrt{1-|v|^2/D^2}+v/D$,
$|v|\le3$, $D\ge10$, and
$\mathcal L_{D,\theta}P=(b,z,a)$, then
\Be\label{projected}
 \pi_{\omega_\theta(v)}P
       =b+\inn{z}{v}-a\,\kappa_D(v),\qquad
 \kappa_D(v)=\frac{|v|^2}{1+\sqrt{1-|v|^2/D^2}} .
\Ee
The Hessian of $\kappa_D$ is uniformly positive definite on
$|v|\le3$ and all its derivatives of fixed order are bounded.
These statements follow also from
$\kappa_D(v)=D^2(1-\sqrt{1-|v|^2/D^2})$.

\begin{lemma}\label{lem:masked}
Fix a positive integer $k$ and
a compact frequency band $c\le|\rho|\le C$ with $c>0$.
Suppose that $10\le D_1\le\cdots\le D_k$, and put
\Be\label{masks}
 m_i(P,\omega)=\sum_{\theta\in\Theta_{D_i}}
       \lambda_{D_i,\theta}(\omega)
       b_{i,\theta}(\mathcal L_{D_i,\theta}P).
\Ee
Here $b_{i,\theta}$ are Schwartz functions on $\R^{d+1}$ of
modulus at most one whose Fourier transforms are supported
in a ball about zero of radius $c_1$, with $c_1>0$ sufficiently
small in terms of $c,C,k$. Constant functions are also allowed.
Let $\mathcal P_0$ be a finite $1$-separated set of parameters
in a cube of side $Z\ge D_k^2$. If $\wh\phi$ is supported in the
given band and $0\le j\le k$, then
\Be\label{masked}
 \left\|\sum_{P\in\mathcal P_0} a_P
       \prod_{i=1}^j m_i(P,\omega)\,
                 \phi(t-\pi_\omega P)\right\|_{p_0}
 \lc \lgp(Z)^{(2+5j)/q}
                 \left(\sum_{P\in\mathcal P_0}|a_P|^{p_0}\right)^{1/p_0}.
\Ee
For $j<k$ it suffices that $Z\ge D_j^2$, with $Z\ge2$ for $j=0$.
The implicit constant is independent of the functions $b_{i,\theta}$.
\end{lemma}

\begin{proof}
By duality, with conjugates of the cutoffs if necessary, it is
enough to estimate the $\ell_q(\mathcal P_0)$ norm of the function
\[
 V(P)=\int_{S^{d-1}}\prod_{i=1}^j m_i(P,\omega)
               (\phi_1*_t g)(\omega,\pi_\omega P)\dd\si(\omega),
\]
where $\phi_1$ is the adjoint one dimensional kernel. We use
Schwartz data and first assume its radial frequency in this
formula is positive. Multiply $V$ by
$w_Z(P)=w((P-P_0)/Z)$, where $P_0$ is the center of the cube
and $w$ is a Schwartz function bounded below by one in modulus
on $[-1,1]^{d+1}$ with Fourier support in a sufficiently small
ball about zero. Such a function is obtained by dilating a
band limited Schwartz function which is nonzero at the origin.
By \eqref{flat-extension} on concentric balls of radii $2^l C_d Z$
and the rapid decay of $w$,
\Be\label{weighted-flat}
 \|w_Z\mathcal E_{\phi_1}g\|_q
               \lc \lgp(Z)^{2/q}\|g\|_q.
\Ee

Expand the product in $V$. For a tuple
$\boldsymbol\theta=(\theta_1,\ldots,\theta_j)$ the innermost
term is $w_Z\mathcal E_{\phi_1}(g\lambda_{\boldsymbol\theta})$,
where $\lambda_{\boldsymbol\theta}=\prod_i\lambda_{D_i,\theta_i}$.
The remaining factors are the multipliers
$b_{i,\theta_i}(\mathcal L_{D_i,\theta_i}P)$ in the space variable
$P$. We verify the Fourier supports at each step. Before multiplication
the extension has Fourier support at $(\rho\omega,\rho)$,
$c\le\rho\le C$, with $\omega$ in all the indicated caps.
The Fourier shift contributed by the $l$th factor is of the form
\[
 (s_l\theta_l+v_l/D_l+a_l\theta_l/D_l^2,\ s_l),
 \qquad v_l\perp\theta_l,\quad |s_l|+|v_l|+|a_l|\le 3c_1 .
\]
For a fixed $i$, include only the factors $l\ge i$.
Since $|\theta_l-\theta_i|\le4/D_i$ for every nonzero term,
the transverse component of the shifted spatial frequency relative
to $\theta_i$ is $O_k(D_i^{-1})$ and the difference between its
longitudinal component and the last frequency is $O_k(D_i^{-2})$.
Indeed $1-\inn{\theta_l}{\theta_i}=|\theta_l-\theta_i|^2/2$
and $|\inn{v_l}{\theta_i}|\le |v_l||\theta_l-\theta_i|$.
The shift from $w_Z$ is $O(c_1/Z)$. Taking $c_1$ small, the last
frequency stays in $[c/2,2C]$. Thus the whole term lies in an
admissible sector for \eqref{RS} at $D_i$, with fixed
enlargements. This verification also applies to the sum over
the finer indices for fixed $\theta_i$ and coarser indices.

Apply \eqref{RS} in $\theta_1$, and remove the factors
$b_{1,\theta_1}$ in the square function by their uniform bound.
Then apply the vector valued version of \eqref{RS} in $\theta_2$,
with $\theta_1$ as vector index. Repeat this procedure. At each
step only the current and the finer factors are still present,
as required in the support calculation. We obtain
\[
 \|w_Z V\|_q
 \lc\lgp(Z)^{5j/q}
 \left\|\left(\sum_{\boldsymbol\theta}
 |w_Z\mathcal E_{\phi_1}(g\lambda_{\boldsymbol\theta})|^2
                                      \right)^{1/2}\right\|_q .
\]
The vector valued form of \eqref{weighted-flat} bounds the last
norm by $C\lgp(Z)^{2/q}\|g\|_q$, because
$\sum_{\boldsymbol\theta}|\lambda_{\boldsymbol\theta}|^2\le1$.
For clarity, both vector valued assertions follow by multiplying
the vector coordinates by independent random signs and applying
the scalar estimates to their sum. For vectors $v_i$ in a Hilbert
space, the second moment of $\|\sum_i\epsilon_i v_i\|$ is
$\sum_i\|v_i\|^2$ and the fourth moment is at most
$3(\sum_i\|v_i\|^2)^2$, by expansion. Since $2\le q\le4$ these
bounds give the required equivalence of $q$th moments. For
\eqref{RS} use the Hilbert space of square summable angular
coordinates on the right. The case of negative frequencies follows
by conjugation.

Finally $w_Z V$ has Fourier support in a fixed ball. If $v$ has
this support, write it as the convolution of itself with a fixed
Schwartz function whose transform equals one on that ball.
H\"older's inequality gives
\[
 |v(P)|^q\lc_N\int |v(X)|^q(1+|P-X|)^{-N}\dd X .
\]
The weights have bounded sum in $P\in\mathcal P_0$ by separation.
Since $|w_Z|\ge1$ on the cube, this proves the desired sampling
estimate and hence \eqref{masked}.
\end{proof}

\section{Iteration of the density decomposition}\label{sec:iterate}

The following argument concerns finite sets of $1$-separated
parameters in $\R^{d+1}$. It will be applied separately to the sets
$S_L$ in Section~\ref{sec:density}. An important point is that we
use different cube sizes in the $L_1$ and $L_2$ estimates.

For a subset $\mathcal C$ of the parameter set, an angular amplitude
$b(P,\omega)$ and a one dimensional profile $\phi$, write
\[
 \mathcal H_{\mathcal C}(\phi,b)(\omega,t)
       =\sum_{P\in\mathcal C} a_P b(P,\omega)\phi(t-\pi_\omega P),
       \qquad |a_P|\le1 .
\]
When $\mathcal C$ is a cube we use the parameters of the set
belonging to it. The norms of $\mathcal H_{\mathcal C}$ are
taken in $\dd\si(\omega)\dd t$.

\begin{proposition}\label{prop:iterate}
Let $d\ge3$. Fix a Schwartz
function $\phi$ whose Fourier transform is supported in a compact
annulus in $\R$. Let $U\ge2$ be dyadic, $1\le E\le U^4$,
$0<\epsilon<1/4$ and $k\ge1$. Define
\Be\label{recursion}
 m_0^*=1,\qquad m_i^*=\left((m_{i-1}^*)^2/E\right)^{1/q}
       =E^{-s(1-(2/q)^i)},\quad 1\le i\le k .
\Ee
For any fixed sufficiently large integer $B$ choose scales
$D_i,X_i,Z_i$, all powers of $U$ up to fixed factors, as specified
in \eqref{scales} below. For every finite $1$-separated set
$\mathcal P_0$ of $N$ parameters and coefficients $|a_P|\le1$,
there exist masks $m_i$ as in \eqref{masks}, with values in $[0,1]$.
Put $b_0=1$, $b_i=\prod_{l=1}^i m_l$. Then
\begin{align}
 \sum_{\ell(Q)=Z_k}\|\mathcal H_Q(\phi,b_k)\|_1
       &\lc \lgp(U)^{C_k} m_k^* N,\label{ite-one}\\
 \sum_{\ell(Q)=X_i}\|\mathcal H_Q(\phi,b_{i-1}-b_i)\|_2^2
       &\lc U^\epsilon\lgp(U)^{C_k} E N,\qquad 1\le i\le k .
       \label{ite-two}
\end{align}
The cubes in these formulas are dyadic parameter cubes. The
constants may depend on $B,k,\epsilon,d,\phi$, and the angular
derivatives of $b_i$ of order $j$ are bounded by $C_{j,k} D_i^j$,
uniformly in $P$.
\end{proposition}

The star in $m_i^*$ denotes a number, whereas $m_i(P,\omega)$
is a function. The identity in \eqref{recursion} follows from
$1/(q-2)=s$. Thus by taking a fixed number of steps we can make
$m_k^*$ as close to $E^{-s}$, up to any prescribed small power
of $U$, as we wish.

\subsection{Choice of the scales and the profiles}
Put $Z_0=1$ and take
\Be\label{scales}
 \begin{split}
 D_i&=(U Z_{i-1})^{1000(d+1)},\qquad
 X_i=(U D_i)^B,\qquad T_i=(100(d+1)X_i)^2,\\
 Z_i&=\text{the least dyadic number at least }1000D_i^2 T_i U .
 \end{split}
\Ee
Only the order of these choices matters. All their logarithms are
bounded by $C_{d,B,k}\lgp(U)$. We take $B\ge10$. Its precise lower
bound for the application to spheres will be given by the estimates
in Section~\ref{sec:physical}. Write $\phi_k=\phi$. Choose a small
$c_1>0$ and Schwartz functions $\phi_0,\ldots,\phi_{k-1}$ with
Fourier transforms supported in a common compact annulus away from
zero, so that $\wh{\phi_{i-1}}=1$ on the $2c_1$ neighborhood of
$\supp\wh{\phi_i}\cup\supp\wh\phi$ for $1\le i\le k$.
Indeed one can first choose nested intervals within the two half
lines and then take $c_1$ sufficiently small. Decrease $c_1$ further
to satisfy Lemma~\ref{lem:masked} for this annulus.

We will prove inductively
\Be\label{ind-one}
 \sum_{\ell(C)=Z_{i-1}}\|\mathcal H_C(\phi_{i-1},b_{i-1})\|_1
       \lc \lgp(U)^{C_{i-1}}m_{i-1}^*N .
\Ee
For $i=1$ this follows from the triangle inequality. In one step
of the induction abbreviate
\[
 D=D_i,\quad X=X_i,\quad T=T_i,\quad Z=Z_{i-1},\quad
 m=m_{i-1}^*,\qquad A=E/m .
\]
In particular $U^{-4s}\le m\le1$ and $A\ge1$.
The letter $C$ in a subscript below denotes a nonempty cube of
side $Z$. Choose a parameter $P_C$ in it. In the coordinates of a
cap $\theta\in\Theta_D$ put
\[
 \begin{split}
 h_C(v,t)
 &=\mathcal H_C(\phi_{i-1},b_{i-1})
              (\omega_\theta(v),t+\pi_{\omega_\theta(v)}P_C)\\
 &=\sum_{P\in C} a_P b_{i-1}(P,\omega_\theta(v))
       \phi_{i-1}(t-\pi_{\omega_\theta(v)}(P-P_C)).
 \end{split}
\]
This function depends on the cap, which we suppress in the
notation. Denote
$\lambda_{D,\theta}(\omega_\theta(v))$ by $\lambda_\theta(v)$.
It is supported on $|v|\le2$ and has uniformly bounded derivatives.

\subsection{A positive measure in the rescaled coordinates}
Let $\zeta$ be a nonnegative smooth function supported in $[-2,2]$
such that $\sum_{n\in\Z}\zeta(t-n)=1$. We shall use the indices
\[
 |n|\le N_0=\lceil 100(d+1) U^{10} Z\rceil,\qquad
 P_{C,n}=P_C+(0,n).
\]
For a fixed large integer $J_0$ and a fixed large $M_0$ let
\[
 L_{C,n,\theta}=
       \sum_{P\in C}(1+|n-\pi_\theta(P-P_C)|)^{-M_0}.
\]
We use nonnegative masses
\Be\label{masses}
 \begin{split}
 \alpha_{C,n,\theta}
 ={}&\int_{|v|\le3}\int_\R
        (1+|n-t|)^{-M_0}|h_C(v,t)|\dd t\dd v\\
    &+\frac{Z}{D} L_{C,n,\theta} .
 \end{split}
\Ee
All constants below may depend on the fixed orders of
differentiation. We take $M_0\ge10$ and $J_0$ at least as large
as the finite order needed in the integration by parts below.

There are two properties of these masses. First,
\Be\label{alpha-sum}
 \sum_{\theta}D^{-(d-1)}\sum_{C,n}\alpha_{C,n,\theta}
       \lc \lgp(U)^{C_{i-1}}m N .
\Ee
Indeed, summing in $n$ costs a constant, and
$\dd\si(\omega_\theta(v))\asymp D^{-(d-1)}\dd v$.
The enlarged caps have bounded overlap. Use \eqref{ind-one}
for the first term, and $\#\Theta_D\lc D^{d-1}$ and
$Z/D\le U^{-4s}$ for the second.

Second, for $|v|\le 5/2$, $|t-n|\le2$,
\Be\label{local-mass}
 \max_{|\gamma|+j\le J_0}
       |\partial_v^\gamma\partial_t^j h_C(v,t)|
                  \lc\alpha_{C,n,\theta}.
\Ee
To prove this, observe that every derivative of positive order
in $v$ of $\pi_{\omega_\theta(v)}(P-P_C)$ is $O_d(Z/D)$.
The difference of this phase from $\pi_\theta(P-P_C)$ is also
$O_d(Z/D)$. Moreover every positive order derivative in $v$ of
$b_{i-1}(P,\omega_\theta(v))$ is $O_{k,J_0}(Z/D)$, by
\eqref{masks}, the preceding scales $D_l\le Z$ and bounded
overlap. These estimates and the Schwartz bounds prove
\eqref{local-mass} for the derivatives with $|\gamma|\ge1$.
For the other derivatives, reproduce $h_C$ by convolution in $t$
with a fixed Schwartz function whose Fourier transform is one
on $\supp\wh{\phi_{i-1}}$. The resulting bound at a fixed $v$
is the weighted integral of $|h_C(v,\cdot)|$ in \eqref{masses},
up to a constant. Equivalently, average the reproduced derivative
over $|v'|\le3$ and bound the difference at $v$ by the estimate
just proved for one $v$ derivative. This proves \eqref{local-mass},
using one additional order of differentiation if needed.

For each $\theta$ place mass $\alpha_{C,n,\theta}$ at
$\mathcal L_{D,\theta}P_{C,n}$. Denote the resulting measure by
$\nu_\theta$. In this definition coincident points are counted
with the sum of their masses. The measure is finite and
\eqref{alpha-sum} bounds its average total mass.

\subsection{Choice of the new cutoff}
Let $H_0$ be the least dyadic number at least $100U^\epsilon$.
An index $(C,n)$ is dense for $\theta$
if its rescaled point belongs to a ball of radius $H$ satisfying
\[
 H_0\le H\le T,\qquad \nu_\theta(B)>A H .
\]
Choose one such ball for each dense index. Select disjoint
witnesses in decreasing order of radius, as in the proof of
\eqref{covering-balls}. Denote them by $B_j$
with radii $H_j$, the family depending on $\theta$. Their triples
cover the dense points, and
\Be\label{radii-mass}
 \sum_j H_j\le A^{-1}\|\nu_\theta\| .
\Ee
At any point which is not dense, every ball containing the point
of radius $H\in[H_0,T]$ has mass at most $AH$. At distances below
$H_0$ we shall use the bound $AH_0$.

Choose a nonnegative Schwartz function $\beta$ on $\R^{d+1}$ of
integral one with Fourier support in $|\xi|\le c_1$. For example
normalize the squared modulus of the inverse transform of a smooth
function supported in the ball of radius $c_1/2$. Put
\Be\label{bnew}
 b_{i,\theta}=\beta*\one_{\bigcup_j 5B_j},
 \qquad m_i(P,\omega)=\sum_\theta
   \lambda_{D,\theta}(\omega)b_{i,\theta}(\mathcal L_{D,\theta}P).
\Ee
These functions have the required Fourier supports and take values
in $[0,1]$. Their angular derivative estimates follow directly
from the partition of unity. For every $K_0>0$, the function
$1-b_{i,\theta}$ and all its derivatives of any fixed order are
$O_{K_0}(U^{-K_0})$ at distance at most four from any dense
point. Outside $\bigcup_j 7B_j$ the same estimate holds for
$b_{i,\theta}$ and its derivatives. In fact the relevant convolution
tails in either case have distance at least $H_0$ from the origin.
The constants are allowed to depend on $\epsilon$ and $K_0$.
The estimate is independent of the number of balls since the
indicator in \eqref{bnew} is at most one.

\subsection{The part retained by the cutoff}
We show that \eqref{ind-one} holds with $i$ replaced by $i+1$.
For each dyadic $Q$ of side $Z_i$ consider the sum
$\mathcal H_Q(\phi_i,b_i)$. For a cap $\theta$ and a ball $B_j$
used in \eqref{bnew}, a point $P$ with
$\mathcal L_{D,\theta}P\in 7B_j$ satisfies
\[
 |\pi_\omega P-\pi_\omega P_j|\lc H_j
       \quad\text{if }|\omega-\theta|\le2/D ,
\]
where $P_j$ is the inverse image of the center of $B_j$.
This follows from \eqref{projected}. Associate with this ball the
set of $(\omega,t)$ with $|\omega-\theta|\le2/D$ and
$|t-\pi_\omega P_j|\le C_d H_j$, choosing $C_d$ twice as large
as needed in the preceding inequality. Include this set in
$\mathcal U_Q$ whenever $Q$ meets the inverse image of $7B_j$.
The inverse image has diameter $O_d(D^2 H_j)$ and thus meets
only a bounded number of cubes of side $Z_i$. It follows from
\eqref{radii-mass} and \eqref{alpha-sum} that
\Be\label{U-sum}
 \sum_{\ell(Q)=Z_i} |\mathcal U_Q|
 \lc \sum_{\theta}D^{-(d-1)}\sum_j H_j
 \lc\lgp(U)^{C_{i-1}}(m/A) N .
\Ee
For the sum outside these sets we have, for every fixed $K_0$,
\[
 \sum_{\ell(Q)=Z_i}
   \|\one_{\mathcal U_Q^c}\mathcal H_Q(\phi_i,b_i)\|_1
              \lc_{K_0} U^{-K_0} N .
\]
Indeed for every parameter and cap, either the cutoff in
\eqref{bnew} is $O_{K_0}(U^{-K_0})$, or we are in the tail
$|t-\pi_\omega P|\gc H_0$ of the profile. Integrate in $t$ and
sum the nonnegative angular partition.

Use \eqref{masked} on each cube $Q$ of side $Z_i$ and sum its
$p_0$th powers. This gives
$\sum_Q\|\mathcal H_Q(\phi_i,b_i)\|_{p_0}^{p_0}
\lc\lgp(U)^{C_k}N$.
By H\"older's inequality on the disjoint union of the sets
$\mathcal U_Q$ with their cube indices, \eqref{U-sum} implies
\[
 \sum_{\ell(Q)=Z_i}\|\mathcal H_Q(\phi_i,b_i)\|_1
 \lc\lgp(U)^{C_i}(m/A)^{1/q} N .
\]
As $(m/A)^{1/q}=m_i^*$, this proves the induction and
\eqref{ite-one}. Notice that the support calculation used the
original parameters, whereas the selection of the balls used
the possibly much smaller masses in \eqref{masses}.

\subsection{The part removed by the cutoff}
We first record an elementary oscillatory integral estimate in the
coordinates \eqref{projected}. For $\ell=(b,z,a)$ let
$P_\ell(v)=b+\inn{z}{v}-a\kappa_D(v)$. Suppose that $u_j(v,t)$,
$j=1,2$, vanish for $|v|>5/2$, have Fourier transforms in $t$
supported in a fixed annulus and satisfy
\[
 |\partial_v^\gamma\partial_t^h u_j(v,t)|
      \le C_{\gamma,h,M} A_j(1+|t|)^{-M}.
\]
Only finitely many such bounds are needed. Then
\Be\label{osc}
 \left|\int u_1(v,t-P_{\ell_1}(v))
      \overline{u_2(v,t-P_{\ell_2}(v))}\dd t\dd v\right|
 \lc A_1 A_2(1+|\ell_1-\ell_2|)^{-s}.
\Ee
A common smooth density in $v$ with bounded derivatives is also
allowed. To see this, take Fourier transforms in $t$. The phase
up to sign is $2\pi\rho P_\ell(v)$ with $\ell=\ell_1-\ell_2$ and
$|\rho|\asymp1$. Put $R=|\ell|$ and suppose $R\ge1$. If
$|a|\le c_d R$ with $c_d$ small, either $|z|$ is a sufficiently
large multiple of $|a|$, and comparable to $R$, or $|b|$ dominates
both other terms in the phase. In the first case differentiate in
the direction $z/|z|$ and in the second in $\rho$. Repeated
integration by parts gives $C_N R^{-N}A_1A_2$. More explicitly,
choose a small fixed $c'_d$ first. For $|z|\ge c'_dR$ the first
case applies by taking $c_d$ sufficiently small compared to $c'_d$.
For $|z|<c'_d R$ the second applies by boundedness of $v$ and
$\kappa_D(v)$.

If $|a|\ge c_d R$, let $v_0$ solve
$\nabla\kappa_D(v_0)=z/a$. There is a unique solution in $|v|<D$,
given by $v_0=(z/a)/\sqrt{1+|z/a|^2/D^2}$. The Hessian of
$\kappa_D$ is bounded below by the identity on $|v|<D$, so the
gradient of the phase in $v$ has size at least $cR|v-v_0|$.
The ball $|v-v_0|\le 2R^{-1/2}$ has volume $O(R^{-s})$.
On a smooth annulus $|v-v_0|\asymp h\ge R^{-1/2}$ with $h\le1$,
rescale by $h$. The rescaled gradient has size at least $cRh^2$
and the higher derivatives are $O_j(Rh^2)$. Applying the operator
$\nabla\Phi\cdot\nabla/(i|\nabla\Phi|^2)$ to the exponential with
phase $\Phi$ and integrating by parts $N$ times gives
$C_N A_1A_2 h^{d-1}(Rh^2)^{-N}$. Here the coefficients and their
rescaled derivatives are $O_j((Rh^2)^{-1})$, as follows by
differentiating the quotient. At distances at least one we obtain
$C_N R^{-N}A_1A_2$ on the fixed support in $v$. Summation with
$2N>d-1$ proves \eqref{osc}, including the previously omitted
bounded values of $R$ by the trivial estimate.

We turn to \eqref{ite-two}. Fix a cube $Q$ of side $X$ and a cap
$\theta$. Since $X\ge Z$ and both are dyadic, $Q$ is the disjoint
union of cubes $C$ of side $Z$. Write $\mathcal L=\mathcal L_{D,\theta}$
and $b=1-b_{i,\theta}$. The part to be estimated for this cap is
the sum over $C\subset Q$ of
\Be\label{removed}
 \lambda_\theta(v)\sum_{P\in C}
 a_P b_{i-1}(P,\omega_\theta(v)) b(\mathcal L P)
                  \phi(t-\pi_{\omega_\theta(v)}P).
\Ee
In the following calculation we use the translated radial variable
$x=t-\pi_{\omega_\theta(v)}P_C$ and write
$w_P(v)=\pi_{\omega_\theta(v)}(P-P_C)$.

Observe that for $e=(0,1)\in\R^d\times\R$ the vector
\[
 \Delta_P(v)=\mathcal L(P-P_C)-w_P(v)\mathcal L e
\]
and all its $v$ derivatives of fixed order are $O_d(Z/D)$.
This follows from the definition of $\mathcal L$ and
$|\theta-\omega_\theta(v)|\lc D^{-1}$. Taylor's formula gives
\Be\label{Taylor}
 b(\mathcal L P)=
 \sum_{|\gamma|<J}
 \frac{\Delta_P(v)^\gamma}{\gamma!}
     (\partial^\gamma b)(\mathcal L P_C+w_P(v)\mathcal L e)
       +O_J((Z/D)^J).
\Ee
All derivatives of $b$ are uniformly bounded by \eqref{bnew}.
We choose the integer $J$ so large, in terms of $d$ and $B$, that
$(Z/D)^J\le X^{-10(d+1)}$. This is possible by \eqref{scales},
since $Z/D\le D^{-1/2}$. It is useful to take a high order Taylor
expansion here. The cube of side $X$ can have many more than
$D$ parameters.

We explain precisely how to retain the cancellation in the
coefficients after this expansion. Put
\begin{align*}
 h_{C,\gamma}(v,x)
  &=\sum_{P\in C} a_P b_{i-1}(P,\omega_\theta(v))
       \frac{\Delta_P(v)^\gamma}{\gamma!}
                          \phi_{i-1}(x-w_P(v)),\\
 v_{C,\gamma}(x)&=(\partial^\gamma b)(\mathcal L P_C+x\mathcal L e).
\end{align*}
In particular $h_{C,0}=h_C$. For $|\gamma|\ge1$ all the derivatives
in \eqref{local-mass} of $h_{C,\gamma}$ are bounded on
$|x-n|\le2$ by $C_J(Z/D)L_{C,n,\theta}$. This follows by
differentiating the sum, using the estimate for $\Delta_P$
and the decay of $\phi_{i-1}$. Thus \eqref{local-mass} holds
for every $h_{C,\gamma}$ with the same mass, up to a fixed
constant.

The contribution of the $\gamma$th term in \eqref{Taylor} to
\eqref{removed} is exactly
\Be\label{reproduce}
 \lambda_\theta(v)
      \left[\phi*_x\big(v_{C,\gamma} h_{C,\gamma}(v,\cdot)\big)\right](x).
\Ee
Indeed the Fourier transform of $v_{C,\gamma}$ in $x$ is supported
in $[-c_1,c_1]$ by \eqref{bnew} and $\mathcal L e=(1,0,0)$.
Before multiplying by $v_{C,\gamma}$ one can replace
$\delta_{w_P(v)}$ by $\phi_{i-1}(\cdot-w_P(v))$, since the final
convolution by $\phi$ only uses frequencies on whose
$c_1$ neighborhood $\wh{\phi_{i-1}}=1$. This proves
\eqref{reproduce} also for the constant part of $b$.
The use of the enlarged profile avoids any absolute value in
the term $h_{C,0}$.

Insert $\sum_n\zeta(x-n)=1$ inside the convolution in
\eqref{reproduce}. We can neglect entries with $|n|>N_0$ and
entries which are dense for the chosen $\theta$, at an arbitrarily
small cost. Here and in the next paragraph we give the details
of this assertion in $L_2$. If $|n|>N_0$, then
$|w_P(v)|\le C_d Z$ and the Schwartz bound on $\phi_{i-1}$
gives a total $L_2(\dd v\dd x)$ norm at most
$C_N N_0^{-N}\#(\mathcal P_0\cap C)$ for the omitted terms of
one cube and cap, for every $N$. If the index is dense, all
$v_{C,\gamma}$ are $O_{K_0}(U^{-K_0})$ on $|x-n|\le2$ by
\eqref{bnew}. Summing using the bounded overlap of $\zeta(x-n)$
and the triangle inequality for the original parameters gives
$C_{K_0} U^{-K_0}\#(\mathcal P_0\cap C)$. The Taylor remainder is
at most $C_J X^{-10(d+1)}\#(\mathcal P_0\cap C)$ in this norm.
Since $X$ is bounded by a fixed power of $U$, we may take $N,K_0$
so large that the first two bounds are at most
$C X^{-10(d+1)}\#(\mathcal P_0\cap C)$ as well.

Write $N_Q=\#(\mathcal P_0\cap Q)$. Sum these error bounds first in
$C\subset Q$ and then take the squared norm. In passing back to the
sphere the squared norm on each cap is multiplied by at most
$CD^{-(d-1)}$. Since the caps have bounded overlap and there are
$O(D^{d-1})$ of them, the total squared error for $Q$ is at most
$C X^{-20(d+1)} N_Q^2$. By packing $N_Q\lc X^{d+1}$, so the errors
are bounded in sum over $Q$ by $CN$.

For each remaining index the summand of \eqref{reproduce}, in the
original variable $t$, is of the form
\[
 u_{C,n,\theta}\big(v,t-\pi_{\omega_\theta(v)}P_{C,n}\big).
\]
The functions $u_{C,n,\theta}$ have all the bounds required in
\eqref{osc}, with $A_j=C\alpha_{C,n,\theta}$. In fact we have
multiplied by a smooth cutoff in $|x-n|\le2$, where
\eqref{local-mass} holds, and then convolved with $\phi$.
The derivatives of $v_{C,\gamma}$ are bounded uniformly, the
angular cutoff is smooth in $v$, and the final convolution gives
both rapid radial decay and the required Fourier support.
There are only a fixed number of Taylor terms. The Jacobian of
the angular chart, after removing $D^{-(d-1)}$, is a uniformly
smooth bounded function.

By \eqref{osc} the sum of the absolute values of the scalar
products in a fixed cube and cap is at most
\[
 C D^{-(d-1)}
 \sum_{I,I'}\alpha_I\alpha_{I'}
       (1+|\mathcal L(P_I-P_{I'})|)^{-s},
 \qquad I=(C,n),\quad I'=(C',n') ,
\]
where the cap is understood and only indices which are not dense
occur. For each $I$ all the distances in this sum are at most
$T$, since $P_C,P_{C'}\in Q$, $N_0\ll X$ and
$\|\mathcal L\|\le C_d$. More precisely they are less than $T/2$
by \eqref{scales}. The sum of the masses within $H_0$ of the
point indexed by $I$ is at most $AH_0$. On a dyadic annulus of
radius $H\ge H_0$ we use $2AH$ for this bound.
As $s\ge1$, the sum in $I'$ with its decay factor is at most
\[
 C A\left(H_0+\sum_{H_0\le H\le T,\ H\ {\rm dyadic}}H^{1-s}\right)
 \lc A U^\epsilon\lgp(U).
\]
The expression with $s=1$ is the reason for using the finite upper
limit $T$ in this argument. Sum in $I$, then over $Q$ and the caps,
and use \eqref{alpha-sum} and $A m=E$. Bounded overlap in $\omega$
and the already estimated errors prove \eqref{ite-two}. This
completes the proof of Proposition~\ref{prop:iterate}.

\section{Counting intersections in dimension three}\label{sec:three}

In dimension three the decay in the scalar product estimate
\eqref{angular-gram} is of order one in the distance between
centers. We use the product structure of the coefficients to
gain a further negative power of the distance after summation.
Throughout this section we fix $j,u$ and use the sets and
weights of Section~\ref{sec:density} with $d=3$.

\subsection{Counting groups in a parameter box}
Let $Q$ be a product of a spatial cube and a radius interval.
Group the points of $S_L\cap Q$ according to the pair
\[
 a=\lfloor\log_2|g(y)|\rfloor,\qquad
 b_0=\lfloor\log_2|h(r)|\rfloor .
\]
Then $a+b_0=j$ or $j-1$. For each nonempty group $i$ take the
product of its two projections. Write $Y_i$ and $N_i$ for the
cardinalities of these projections and $B_i=Y_iN_i$. The resulting
rectangles are disjoint and lie in $\wt E_L\cap Q$. Thus
$\sum_i B_i\lc W_L(Q)$. We require a little more than this
inequality in order to sum over pairs of groups.

\begin{lemma}\label{lem:bins}
If $Q,Q'$ are two boxes, possibly from different radius scales
$L,L'$, and $B_i,B'_{i'}\le P_0$ with $P_0\ge2$, then
\Be\label{bin-max}
 \sum_{i,i'}\max(B_i,B'_{i'})
 \lc\lgp(P_0)^2\big(W_L(Q)+W_{L'}(Q')\big).
\Ee
\end{lemma}

\begin{proof}
Let $m_0$ be the larger of the two numbers of
groups. If $m_0\le C_\tau\lgp(P_0)$, the bound follows on using
$\max(B_i,B'_{i'})\le B_i+B'_{i'}$ and disjointness. Otherwise
the largest and smallest center indices in the more populated box
differ by at least $m_0/2-1$. Pair a center from the largest index
with a radius from the smallest one. Its contribution to the weight
is at least $2^{\tau(m_0/2-3)}$. If $C_\tau$ is sufficiently large,
this dominates $m_0^2P_0$, which bounds the left side.
\end{proof}

\subsection{Intersections of shells}

\begin{lemma}\label{lem:three}
Let $D$ be sufficiently large and $C_1\sqrt D\le l\le D$. Suppose
that three points of $\R^3$ have mutual distances at least $l$.
For $0\le T\le C_0D$ the intersection of the three shells with
these centers, common radius $T$ and thickness $C_0$ contains at
most $C D^{7/2}l^{-3}$ points of a $1$-separated set. Here $C_1$
is sufficiently large in terms of $C_0$.
\end{lemma}

\begin{proof}
Place disjoint balls of radius $1/3$ at the points to be counted.
It suffices to estimate the volume of the intersection after
increasing the thickness by one. Take the farthest two centers to
be the origin and $(a_1,0,0)$, and the third one to be
$(b_1,b_2,0)$, where $0\le b_1\le a_1$ and $b_2\ge0$. At a common
point $(x,y,z)$ the three squared distances equal $T^2+O(D)$.
Subtracting the first from the other two, we get
\[
 x=a_1/2+O(D/a_1),\qquad
 2b_2y=-b_1(a_1-b_1)+b_2^2+O(D).
\]
If $b_2<l/10$, both $b_1$ and $a_1-b_1$ are at least $0.9l$.
Since $|y|\lc D$ and $l^2\ge C_1^2D$, a nonempty intersection
forces $b_2\gc l^2/D$. This bound is immediate when $b_2\ge l/10$.
It follows that the area of the projection on the first two
coordinates is at most $CD^2/(a_1b_2)\lc D^3/l^3$.
For each fixed $(x,y)$ the condition
$|z^2-(T^2-x^2-y^2)|\le CD$ allows a total length at most
$C\sqrt D$ in the last coordinate. Multiplying the bounds gives
the conclusion.
\end{proof}

\begin{lemma}\label{lem:inc}
Let $X$ and $Z$ be finite $1$-separated subsets of $\R^3$.
Suppose that every ball of radius $l$ centered in $X$ contains
at most $Cul$ points of $X$. With the parameters of
Lemma~\ref{lem:three}, the number $I$ of pairs $(x,z)\in X\times Z$
such that $||x-z|-T|\le C_0$ satisfies
\Be\label{inc}
 I\lc ul\,\#Z+D^{7/6}l^{-1}\#X\,(\#Z)^{2/3}.
\Ee
\end{lemma}

\begin{proof}
By the hypothesis we can color $X$ greedily with $O(ul)$ colors
so that points of the same color are at distance at least $l$.
For a color of size $A_0$, write $d_z$ for the number of its
neighbors at $z$. Counting triples of distinct neighbors in two
ways gives, by Lemma~\ref{lem:three},
\[
 \sum_z\binom{d_z}{3}\lc D^{7/2}l^{-3}A_0^3 .
\]
The terms with $d_z\le2$ contribute at most $2\#Z$ to the count
for this color. For the remaining terms use
$d_z^3\le27\binom{d_z}{3}$ and H\"older's inequality. Their sum is
at most $CD^{7/6}l^{-1}A_0(\#Z)^{2/3}$. Sum over the colors.
\end{proof}

\subsection{Bounds for pairs of parameters}
Let $P=(y,r)$, $P'=(y',r')$ and $D_0=|y-y'|$. For $w\ge1$ define
\Be\label{K}
 K_w(P,P')=
 \frac{rr'}{w+D_0}
 \sum_{\pm,\pm}\left(1+\frac{|r\pm r'\pm D_0|}{w}\right)^{-20}.
\Ee
The two signs vary independently. This positive kernel will
control the scalar products in Section~\ref{sec:physical} when
$w=1$. We also need it at lower frequencies. For
$\eta\in\Coi((1/4,4))$ put
\Be\label{U}
 U_{P,w}^{\pm}(\xi)=\frac{r}{|\xi|}
 e^{2\pi i(-\inn{y}{\xi}\,\pm r|\xi|)}\eta(w|\xi|).
\Ee
We allow the cutoffs to range over a bounded family with this
support. For either choice of signs,
\[
 |\inn{U_{P,w}^{\pm}}{U_{P',w}^{\pm}}|\lc K_w(P,P').
\]
Indeed, in polar coordinates the angular integral is
$2\sin(2\pi D_0\rho)/(D_0\rho)$, with $\rho=|\xi|$. For
$D_0\ge w$ expand the sine into exponentials and integrate by
parts in $w\rho$. For $D_0<w$ the quotient and its derivatives
in $w\rho$ are uniformly bounded on the support. In this case
the radial change of variables gives the factor $w^{-1}$.
In either case $K_w$ is bounded by a constant times the
expression in \eqref{K} with denominator $w+D_0+|r-r'|$
and decay exponent $19$, since
$|r-r'|\le D_0+|r\pm r'\pm D_0|$ for all the signs.

\begin{lemma}\label{lem:tails}
Let $\omega_0=1/1000$. The following estimates hold with
$P\in S_L$, $P'\in S_t$, $1\le w\le\min(L,t)$.
\Benu[(i)]
\item For $t=L$ and $w\le D\le20L$,
\Be\label{farD}
 \sum_{D\le|P-P'|<2D}K_w(P,P')
 \lc w u D^{-1/40}\lgp(uD)^2 M_L .
\Ee
The sum over $|P-P'|>20L$ is at most $C u(w/L)^{20}M_L$.
\item For $L^{1-\omega_0}\le t\le L/100$ and $S=L/t$,
\Be\label{close}
 \sum_{P\in S_L,\ P'\in S_t}K_w(P,P')
 \lc w u \lgp(uL)^2 L^{-1/40} S^4 (M_L+M_t).
\Ee
\Eenu
\end{lemma}

\begin{proof}
We give the details with the parameter $w$, as it will vary in the
proof of the next section. For (i) use boxes of side $cD$ in
parameter space, where $c$ is a sufficiently small absolute constant.
Each box has a bounded number of partners for the specified
distances. Put $S=1$. For (ii) first take $D_0\le10L$, set $D=L$
and use spatial cubes of side $cL$. Divide the two radius intervals
into a bounded number of intervals of lengths at most $cL$ and
$ct$, respectively. Again each box has a bounded number of partners.
In both cases we only estimate the indicated pairs in a box pair.
This restriction causes no problem since we are summing absolute
values.

Group the parameters in each box as in Lemma~\ref{lem:bins}.
For one group on either side the counts satisfy
\[
 B_1\lc uD,\qquad B_2\lc uD S^2 .
\]
For equal scales these follow directly from \eqref{density}. In the
other case divide the small-radius spatial cube into $O(S^3)$ cubes
of side at most $ct$. Each subcube which contains a center of the
second group, together with the entire radius interval of the box,
meets $S_t$ and lies in a ball of radius $t$. Thus its completed
product has size at most $Cut$, proving the second bound.

Fix the two radii. Let $X,Z$ be the sets of centers actually used
at these radii on the two sides. Take $l=D^{19/20}$ and suppose
first that $D$ is large. The hypothesis on $X$ in
Lemma~\ref{lem:inc} follows from \eqref{density} at the fixed
larger radius. For an interval of length one in the possible
distances $D_0\lc D$ we therefore have
\begin{align*}
 I&\lc uD^{19/20}Y_2+D^{13/60}Y_1Y_2^{2/3}\\
  &\lc uD^{19/20} S^2\max(Y_1,Y_2).
\end{align*}
Indeed $Y_2\lc uDS^2$ and $13/60+2/3=53/60<19/20$.
For bounded $D$ the last bound follows by packing.

Write $B_*=\max(B_1,B_2)$ and $N_*=\max(N_1,N_2)$. On the pairs
under consideration $w+D_0+|r-r'|\gc D$. Divide the distances
$D_0$ into unit intervals. The sum of the suprema of each of the
decay factors in \eqref{K}, with exponent $19$, is $O(w)$ over
these intervals. Use the preceding incidence bound and then sum
over the $N_1N_2$ pairs of radii. Since
$N_1N_2\max(Y_1,Y_2)\le B_*N_*$, the resulting bound for the group
pair is
\[
 C(L^2/S)wu S^2 B_*D^{-1/20}N_* .
\]
Alternatively, sum \eqref{K} first in the radius on the side with
$N_*$ choices. This costs $O(w)$, and there are at most
$CuDS^2/N_*$ centers on that side. We obtain the bound
$C(L^2/S)wu S^2B_*N_*^{-1}$. Taking the geometric mean yields
\Be\label{group-tail}
 C L^2 w u S B_* D^{-1/40}.
\Ee
By \eqref{bin-max} with $P_0=C uDS^2$, summation in the groups and
the boxes proves \eqref{farD}. In the second case use
$L^2 W_t=S^2 M_t$ and $\lgp(uLS^2)\lc\lgp(uL)$.
This even gives $S^3$ in place of $S^4$ for this part of
\eqref{close}.

For $D_0\asymp U\ge10L$ fix a large point. By the observation
following \eqref{density} there are at most $Cut(U/t)^3$ small
points at this distance. Each entry is at most
$CLt U^{-1}(w/U)^{20}$. Summing dyadically in $U$ and then over
the large points gives a bound of $CuS(w/L)^{20}M_L$.
Since $w\le t\le L$, we have
$(w/L)^{20}\le w/L$, which suffices for \eqref{close}. The same
argument for $t=L$ proves the last assertion of (i), since
$|P-P'|>20L$ implies $D_0>10L$.
\end{proof}

\section{Interactions of different radius scales}\label{sec:far}

Fix the height $j$ and the density $u$. For dyadic scales
$t\le L/100$ write $P=(Y,r)\in S_L$ and $Q=(z,\rho)\in S_t$.
For each $P$ the shell
\Be\label{shell}
 \big||Y-z|-r\big|\le 5t
\Ee
is covered by $O((L/t)^{d-1})$ cubes of side $t$. Each such
cube times the radius interval $[t,2t)$ is covered by a bounded
number of parameter balls of radius $t$. By \eqref{density},
the number of possible $Q$ is at most $Cut(L/t)^{d-1}$.
The scalar product bound \eqref{angular-gram} for amplitudes with
bounded $C^J$ norms gives a factor $Ct^s$ for each such pair.
Thus the bound for a fixed $P$ is
\Be\label{elementary}
 C t^s ut(L/t)^{d-1}=C u L^{2s}t^{1-s}.
\Ee
For $d\ge4$ the power of $t$ is negative. For the remainder of
this section let $d=3$. In this case $s=1$ and the bound in
\eqref{elementary} is independent of $t$. We obtain a summable
bound in $t$ by treating all sufficiently large $L$ together.

\subsection{A partition of the scales}
Fix the constants
\Be\label{params}
 \alpha=10^{-4},\quad \beta_0=\alpha/16,\quad c_*=\alpha/4,\quad
 B_*=10^4,\quad T_0=(C_0(2+u))^{100/\beta_0},
\Ee
where $C_0$ is a sufficiently large absolute constant. In particular
$u\le t^{\beta_0/100}$ when $t\ge T_0$. Consider only the
finitely many scales $L\ge T_0$ with $S_L\ne\varnothing$.
Partition their indices $k=\log_2 L$ into the intervals
$[\varkappa^m,\varkappa^{m+1})$ with $\varkappa=(1-\omega_0)^{-1}$. We call the scales
from one nonempty interval a group of scales, keeping its original
index $m$. Color the groups by the residue class of $m$ modulo
an integer $J$ with
$\varkappa^{J-1}\ge B_*$. Then
\begin{align}
 L\ge t\ \text{in the same group}
       &\ \Longrightarrow\ t\ge L^{1-\omega_0},\label{one-group}\\
 L\ \text{in a later group of the same color as }t
       &\ \Longrightarrow\ L\ge t^{B_*}.\label{later}
\end{align}
Indeed, the ratio of the two indices $k$ in the first case is at
most $\varkappa$ and in the second case at least $\varkappa^{J-1}$. The number of
colors is absolute. In the next three subsections we fix one color
and suppress it in the notation.

Fix a scale $t\ge T_0$ in this color. Let $\II_>(t)$ be the set
of all scales in the strictly later groups of the color, and put
$M_>=\sum_{L\in\II_>(t)}M_L$. Take arbitrary subsets
\[
 \ZZ\subset S_t,\qquad \A\subset\bigcup_{L\in\II_>(t)} S_L.
\]
For $P=(Y,r)\in\A$ and $Q=(z,\rho)\in\ZZ$ we call the pair a
contact of sign $\epsilon$ if
$||Y-z|-r+\epsilon\rho|\le t^{\beta_0}$. Count both signs by
\[
 I_t(\A,\ZZ)=\sum_{\epsilon=\pm1}
 \#\{(P,Q)\in\A\times\ZZ:||Y-z|-r+\epsilon\rho|\le t^{\beta_0}\}.
\]

\begin{proposition}\label{prop:contacts}
There is an absolute constant $A_0$ such that for the sets above
\Be\label{contacts}
 t I_t(\A,\ZZ)\le A_0 t^{-c_*}(M_>+M_t).
\Ee
The constant is independent of the number of groups.
\end{proposition}

In particular, $M_t$ occurs only once on the right of
\eqref{contacts}. This fact will be important when we sum the
estimate in $t$.

\subsection{Large spheres with many nearby parameters}
Put $H=t^{1/2}$. A point $P\in\A\cap S_L$ will be called dense if
there are at least $t^\alpha$ points of $\A\cap S_L$ at distance
at most $H$ from $P$. Denote the dense points by $\A_1$ and the
remaining ones by $\PP$. All neighbors in this definition are
taken at the same scale $L$.

For $\theta\in S^2$ define
\[
 d_P(\theta)=\#\{(Y',r')\in\A\cap S_L:
 |P'-P|\le3H,\ |\inn{Y'-Y}{\theta}+r'-r|\le20t^{\beta_0}\},
\]
where $P'=(Y',r')$. The image of surface measure on $S^2$ under
any coordinate projection is a constant multiple of Lebesgue
measure on $[-1,1]$. Thus each point at parameter distance
comparable to $D$ contributes at most $C\min(1,t^{\beta_0}/D)$
to the integral of $d_P$. Indeed for $D\gg t^{\beta_0}$ the
condition is empty unless $|Y'-Y|\gc D$. Summing in dyadic $D$
by \eqref{density}, and including $P$ itself, gives
\Be\label{angular}
 \int_{S^2} d_P(\theta)\dd\si(\theta)
       \lc u t^{\beta_0}\lgp(t).
\Ee

For a contact put $\theta=(z-Y)/|z-Y|$. Call this direction bad
for $P$ if $d_P(\theta)>t^{\alpha/2}$. Even the $Ct/L$
neighborhood of the set of bad directions has area at most
$Cu t^{\beta_0-\alpha/2}\lgp(t)$. To see this, replace $20$ by
$21$ in the definition of $d_P$ and apply \eqref{angular} and
Chebyshev's inequality. The enlargement is permissible because
$3HCt/L\le t^{\beta_0}$ by \eqref{later}.

All contacts for a fixed $P$ satisfy \eqref{shell}. A spherical cap
of radius $t/L$ cuts out of this shell a set covered by a bounded
number of cubes of side $t$. Together with the small radius interval,
each such cap therefore contributes at most $Cut$ points of $S_t$.
Take a maximal $t/L$-separated set of bad directions. The caps of
half this radius are disjoint and belong to the enlarged set of
bad directions. The caps of radius $t/L$ cover all bad directions.
Consequently the number of contacts for $P$ in bad directions is at
most
\[
 C u^2 t^{\beta_0-\alpha/2}\lgp(t)L^2/t .
\]

For the other contacts with $P\in\A_1$ fix the sign and attach
to each pair $(P,Q)$ a point $P'\in\A\cap S_L$ with
$|P-P'|\le H$. There are at least $t^\alpha$ choices. Conversely,
given $P'$, the point $Q$ belongs to a shell as in \eqref{shell}
with $P'$ in place of $P$ and a possibly larger constant. There
are at most $CuL^2/t$ choices of $Q$. For fixed $P',Q$ choose
one admissible point $P_0=(Y_0,r_0)$ with good direction $\theta_0$,
if such a point exists. Every other admissible $P$ satisfies
$|P-P_0|\le2H$. Taylor's formula for $|z-Y|$ at $Y_0$, together
with the two contact conditions of the same sign, gives
\[
 |\inn{Y-Y_0}{\theta_0}+r-r_0|
 \le 2t^{\beta_0}+CH^2/L\le20t^{\beta_0}.
\]
There are at most $t^{\alpha/2}$ such points since $\theta_0$ is
good for $P_0$. Counting the triples in the two orders, adding the
bad directions and summing over the scales, we obtain
\Be\label{dense}
 \begin{split}
 t I_t(\A_1,\ZZ)&\lc
 \left(ut^{-\alpha/2}
   +u^2 t^{\beta_0-\alpha/2}\lgp(t)\right)M_>\\
 &\lc t^{-c_*}M_>.
 \end{split}
\Ee

\subsection{Two estimates at lower frequencies}
We prove Proposition~\ref{prop:contacts} by induction on the number
of groups of the color, allowing arbitrary subsets at each step.
With a single group there is nothing to prove. Suppose that
\eqref{contacts} holds with constant $A_0\ge1$ for every strictly
smaller number of groups. In particular it holds for the collection
of groups after the group containing $t$. Let
\[
 W=t^{4\alpha},\qquad V=2^n W,\qquad
 t^{8\alpha}\le V<2t^{8\alpha}.
\]

\begin{lemma}\label{lem:band}
Under the induction hypothesis, for $W\le w\le V$ we have
\begin{align}
 \left\|\sum_{P\in\PP} U_{P,w}^{\pm}\right\|_2^2
        &\lc (1+A_0)t^{-2\alpha} M_>,\label{large-band}\\
 \left\|\eta(w|\xi|)\sum_{(z,\rho)\in\ZZ}
       e^{2\pi i(-\inn{z}{\xi}\,\pm\rho|\xi|)}\right\|_2^2
        &\lc w^{-2}u\lgp(t)\#\ZZ .\label{small-band}
\end{align}
The smooth cutoffs in the two estimates may be different.
\end{lemma}

\begin{proof}
For \eqref{small-band} the angular integral following \eqref{K}
gives the entrywise bound
$Cw^{-2}(w+|Q-Q'|)^{-1}$. The extra factor $w^{-2}$ arises
because the two factors $|\xi|^{-1}$ in \eqref{U} are absent.
When $|Q-Q'|>10t$, there is the additional decay
$(w/|Q-Q'|)^{16}$. There are at most $Cuw$ points of $S_t$
within distance $w$ of $Q$. Between $w$ and $10t$, each dyadic
annulus gives a row sum bounded by $Cuw^{-2}$, by \eqref{density}
and a bounded covering for distances comparable to $t$. Beyond
$10t$ use the packing bound following \eqref{density} and the
additional decay. This proves \eqref{small-band}.

For \eqref{large-band} first fix $L\in\II_>(t)$. At distances
at most $H$ a point of $\PP\cap S_L$ has fewer than $t^\alpha$
neighbors in $\A\cap S_L$. By \eqref{K} this part contributes at
most $C(t^\alpha/w)M_L\le Ct^{-3\alpha}M_L$. For the distances
larger than $H$, \eqref{farD} and the tail estimate there give
a contribution bounded by
\[
 C\left(wu H^{-1/40}\lgp(uH)^2+u(w/L)^{20}\right)M_L
 \lc t^{-2\alpha}M_L .
\]
Indeed, $H^{-1/40}=t^{-1/80}$, $w<2t^{8\alpha}$ and
$u\le t^{\beta_0/100}$. This proves the required bound separately
at every scale.

Within a single later group we handle pairs whose scale ratio is
less than $100$ by Cauchy--Schwarz using this fixed scale bound.
Each scale has a bounded number of such partners. For all remaining
pairs of that group \eqref{one-group} permits the use of \eqref{close}.
For larger scale $L$ the ratio satisfies $S^4\le L^{4/1000}$.
Since $L\ge t^{B_*}$ the factor
$wu\lgp(uL)^2 L^{-1/40}S^4$ is bounded by $CL^{-1/100}$.
For fixed larger scale there are at most $1+\log_2 L$ smaller scales.
For fixed smaller scale the sum over the larger ones is geometric.
Both sums of coefficients are bounded by $Ct^{-2\alpha}$.

We give more detail for pairs in distinct later groups. Write $v$
for their smaller scale and $L$ for their larger one. Thus
$v\ge t^{B_*}$ and $L\ge v^{B_*}$. At a contact of width
$v^{\beta_0}$, \eqref{K} is bounded by $Cv$. The induction
hypothesis at $v$, applied to all its later groups together, gives
a bound $C A_0 v^{-c_*}M_>$ for this part.

For other pairs we shall use the following estimate for a fixed
large point $P=(Y,r)$:
\Be\label{noncontact}
 \sum_{\substack{Q=(z,\rho)\in S_v\\
    ||Y-z|-r\pm\rho|>v^{\beta_0}\ {\rm for\ both\ signs}}}
 K_w(P,Q)\lc u (w/v^{\beta_0})^{16} L^2 .
\Ee
It holds whenever $1\le w\le v^{\beta_0}$ and $L\ge v^{B_*}$.
In the region $||Y-z|-r|\le5v$ there are at most $CuL^2/v$
points. Each entry is bounded by $Cv(w/v^{\beta_0})^{16}$.
For $D\le||Y-z|-r|<2D$, $5v\le D\le 12L$, the same covering
by cubes of side $v$ gives at most $CuL^2 D/v^2$ points.
Using $|r-\rho|\gc L$ in the improved denominator following
\eqref{K}, the entry is at most $Cv(w/D)^{16}$. This gives
a convergent geometric sum. For $|Y-z|>10L$, sum over dyadic
distances $U\ge10L$ using $Cuv(U/v)^3$ points and the entry
$CLv U^{-1}(w/U)^{20}$. This contribution is at most
$CuL^2(L/v)(w/L)^{20}$, which is admissible in \eqref{noncontact}.

It follows that the total for pairs in distinct later groups is at
most
\[
 C\sum_{\substack{v\ge t^{B_*}\\v\ {\rm dyadic}}}
     \left(A_0 v^{-c_*}+u (w/v^{\beta_0})^{16}\right)M_>
 \lc (1+A_0)t^{-2\alpha} M_>.
\]
Here $B_*c_*>2\alpha$ and
$16(B_*\beta_0-8\alpha)>2\alpha+\beta_0/100$.
This proves \eqref{large-band}.
\end{proof}

\subsection{Completion of the induction}
We use positivity to pass from the contact condition at width
$t^{\beta_0}$ to a smooth expression at the larger width $W$.
Choose a nonnegative even Schwartz function $\phi$ on $\R$ with
$\phi\ge1$ on $[-1,1]$ and $\supp\wh\phi\subset[-1,1]$.
For example, take the square of a real even Schwartz function with
small Fourier support which is nonzero at the origin, dilate it
and multiply by a constant. Fix one of the signs $\epsilon$ and
put $D_0=|Y-z|$, $a_0=r-\epsilon\rho$. For $b>0$ set
\Be\label{J}
 J_b^\phi(P,Q)=\frac r{D_0}
 \left[\phi\left(\frac{D_0-a_0}{b}\right)
          -\phi\left(\frac{D_0+a_0}{b}\right)\right] .
\Ee
At $D_0=0$ use the continuous extension. All sums in the rest of
this subsection are over $\PP\times\ZZ$.

We claim that
\begin{align}
 t\,\#\{(P,Q):|D_0-a_0|\le t^{\beta_0}\}
     &\lc t\left|\sum J_W^\phi(P,Q)\right|+t^{-2}M_>,
       \label{positive}\\
 t\sum |J_V^{\phi_1}(P,Q)|&\lc uM_>,\label{coarse}
\end{align}
where in \eqref{coarse} we may take any real even $\phi_1$ from
a bounded family of Schwartz functions. To verify the first bound,
consider $r/2\le D_0\le2r$. The first term in \eqref{J} is
nonnegative, and it is at least $1/2$ at a contact. The absolute
value of the second term is at most $C_N(W/L)^N$.
For $D_0<r/2$, evenness and the mean value theorem give the same
bound for the difference, after taking one additional order of
decay of $\phi'$. For $D_0>2r$ the bound is $C_N(W/D_0)^N$.
The number of small points in a spatial ball of radius $U\ge L$
is at most $Cut(U/t)^3$. Hence after multiplication by $t$, all
errors for a fixed $P$ are at most
\[
 C_N u L^2(L/t)(W/L)^N\lc t^{-2}L^2,
\]
where $N=30$ suffices by \eqref{later}. This proves
\eqref{positive}. For \eqref{coarse} use the same estimates away
from $r/2\le D_0\le2r$, with $V$ in place of $W$. In this region
the shell $|D_0-r|\le5t$ contains at most $CuL^2/t$ points and
$|J_V^{\phi_1}|\lc1$. On the shells $|D_0-r|\asymp D\ge5t$
use at most $CuL^2D/t^2$ points and the bound $C_N(V/D)^N$.
Since $V<t$, the sum proves \eqref{coarse}.

We now use the following exact identity in dimension three
\Be\label{identity}
 J_b^\phi(P,Q)=-2b\operatorname{Im}\int_{\R^3}
 \frac r{|\xi|}e^{2\pi i(\inn{z-Y}{\xi}-a_0|\xi|)}
             \wh\phi(b|\xi|)\dd\xi .
\Ee
In fact, on taking the imaginary part and integrating first over
the sphere, the integral on the right before multiplication by
$-2b$ becomes
\[
 -\frac{2r}{D_0}\int_0^\infty
    \sin(2\pi D_0 v)\sin(2\pi a_0 v)\wh\phi(bv)\dd v.
\]
The product formula for the sines and Fourier inversion in one
dimension give \eqref{identity}. This also proves it at $D_0=0$
by continuity.

Choose an even real smooth function $\zeta$ equal to one on $[-1,1]$
and supported in $[-2,2]$. Write
\begin{align*}
 \wh\phi(Wv)={}&\wh\phi(Wv)\zeta(Vv)\\
 &+\sum_{w=W,2W,\ldots,V/2}
 \wh\phi(Wv)\big(\zeta(wv)-\zeta(2wv)\big).
\end{align*}
In \eqref{identity} with $b=W$ the first term is
$(W/V)J_V^{\phi_1}$, where
$\wh{\phi_1}(v)=\wh\phi((W/V)v)\zeta(v)$. The Schwartz seminorms
of $\phi_1$ are uniformly bounded. Its contribution to
\eqref{positive} is therefore at most $C u(W/V) M_>$.
In the other terms the multipliers are supported where
$1/2\le wv\le2$ and are smooth with uniform bounds in $wv$.
Use one of these multipliers on the large sphere side of the
integral and insert a slightly larger cutoff on the other side.
After summation in $P,Q$, Cauchy--Schwarz and
Lemma~\ref{lem:band} bound the term at $w$ in \eqref{positive} by
\[
 C t W (1+A_0)^{1/2} t^{-\alpha}M_>^{1/2}
 w^{-1}\big(u\lgp(t)\#\ZZ\big)^{1/2}.
\]
Now $\sum_w W/w\le2$ and $t(\#\ZZ)^{1/2}\le M_t^{1/2}$.
Since $u\le t^{\beta_0/100}$, summation over $w$ and the signs
gives
\[
 t I_t(\PP,\ZZ)\lc (1+A_0)^{1/2}t^{-c_*}(M_>+M_t).
\]
Together with \eqref{dense} this proves \eqref{contacts} if we
choose $A_0$ so large that $C(1+\sqrt{1+A_0})\le A_0$.
The induction is complete. The square root here comes from the
fact that the induction hypothesis was needed only in
\eqref{large-band}.

\subsection{Summation over later groups}
Fix a color and a scale $t\ge T_0$ of this color.
At a contact, $D_0=|Y-z|\asymp L$, so $K_1(P,Q)\lc t$.
For a fixed $P$ the sum over the other pairs is bounded by
\eqref{noncontact} with $w=1$ and $v=t$. Using \eqref{contacts}
for all later groups together, we obtain
\Be\label{all-later}
 \sum_{L\in\II_>(t)}\ \sum_{P\in S_L,\ Q\in S_t}
       K_1(P,Q)
 \lc (t^{-c_*}+ut^{-16\beta_0})(M_>+M_t).
\Ee
For any dyadic $L_0\ge T_0$, summing over $t\ge L_0$ in this
color costs at most
$C(L_0^{-c_*}+uL_0^{-16\beta_0})\sum_{L\ge L_0}M_L$.
The constant is independent of the number of groups.

\section{Return to the spherical measures}\label{sec:physical}

We now combine the local estimates of Section~\ref{sec:iterate}
with the bounds for distant pairs. Recall the sets $S_L$, weights
$W_L$ and functions $F_P^\chi$ of Section~\ref{sec:density}.
As in the discrete inequality, $\chi$ is radial.

\subsection{Two approximation estimates}
Let $\phi$ be the one dimensional Schwartz function defined by
$\wh\phi(v)=\chi(ve_1)$. Then
\Be\label{model}
 F_P^\chi(x)=\phi(|x-y|-r)
   +O_N\left(r^{-1}(1+||x-y|-r|)^{-N}\right),\qquad r\ge1 .
\Ee
To prove this, translate the center to zero and write
$x=(r+t)\omega$, $t\ge-r$. The integral of $\check\chi(t\omega-z)$
over $z\in\omega^\perp$ is $\phi(t)$ by one dimensional Fourier
inversion. On the part of the sphere parametrized by
$z+\sqrt{r^2-|z|^2}\,\omega$, $|z|\le r/2$, the difference from
the tangent plane in the normal coordinate is at most $C|z|^2/r$
and the surface Jacobian is $1+O(|z|^2/r^2)$. Along the line
segment between the two arguments of $\check\chi$ the length of
the argument is bounded below by $c(|t|+|z|)$, since the change
in the normal coordinate is $O(|z|)$ and the transverse length is
$|z|$. The mean value theorem and the Schwartz estimates therefore
give an integrated error at most $C_Nr^{-1}(1+|t|)^{-N}$.
On the remainder of the sphere the distance to $x$ is at least
$c(r+|t|)$, by the cosine law. The tail of the tangent plane
integral satisfies the same bound using $|z|>r/2$. This proves
\eqref{model}.

For a smooth angular amplitude $a$ put
\[
 K_{P,a}(x)=a\left(\frac{x-y}{|x-y|}\right)\phi(|x-y|-r).
\]
The value at the center has no significance. Suppose a cube of
side $Z$ contains $P=(y,r)$ and $P_*=(y_*,r_*)$, where
$r,r_*\asymp L$ and $L\ge C_d Z^3$, $Z\ge1$. In the coordinates
$x=y_*+(r_*+t)\omega$ compare $K_{P,a}(x)$ with
\[
 a(\omega)\phi(t-\pi_\omega(P-P_*)).
\]
On $|t|\le r_*/2$ the difference between the two radial arguments
is $O_d(Z^2/L)$ and the difference of the directions is
$O_d(Z/L)$. This follows by expanding the length of
$(r_*+t)\omega-(y-y_*)$ about $(r_*+t)\omega$.
For $j=1,2$ the $L_j(\dd x)$ norm of the difference on this
region is at most
\[
 C L^{(d-1)/j}\|a\|_{C^1}\,Z^2/L .
\]
Indeed the radial error is bounded by one after increasing the
constant in the lower bound for $L$, and the mean value theorem
retains rapid decay in $t-\pi_\omega(P-P_*)$. Outside the region
the $L_j$ norm of $K_{P,a}$ is at most
$C_N L^{-N}\|a\|_\infty$ by rapid decay. Consequently for
parameters in such a cube $Q$, writing $a(P,\omega)$ for the
angular amplitude and $N_Q$ for their number, we have
\Be\label{flat-back}
 \begin{split}
 \left\|\sum_{P\in Q}a_P K_{P,a(P,\cdot)}\right\|_j
 &\lc L^{(d-1)/j}\left(\|\mathcal H_Q(\phi,a)\|_j+
          \frac{Z^2}{L}N_Q\sup_{P\in Q}\|a(P,\cdot)\|_{C^1}\right),
 \quad j=1,2 .
 \end{split}
\Ee
A common translation in $t$ by $\pi_\omega(P_*)$ preserves the
norm for each $\omega$. This accounts for the unshifted notation
$\mathcal H_Q$ on the right.

\subsection{Scalar products with angular amplitudes}
The gain at large parameter distances will allow us to absorb
the angular derivatives in \eqref{flat-back} and in the following
lemma. We include a proof in order to keep track of their cost.

\begin{lemma}\label{lem:angular-gram}
Let $d\ge3$ and let $\wh\phi$ be smooth with compact support
away from zero. For every integer $N\ge1$ there is $J=J(d,N)$
such that, with $P=(y,r)$, $P'=(z,\rho)$, $r,\rho\ge1$ and
$D_0=|y-z|$,
\Be\label{angular-gram}
 |\inn{K_{P,a}}{K_{P',a'}}|
 \lc_N \|a\|_{C^J}\|a'\|_{C^J}
 \frac{(r\rho)^s}{(1+D_0)^s}
         \sum_{\pm,\pm}(1+|r\pm\rho\pm D_0|)^{-N}.
\Ee
The denominator may be replaced by $(1+D_0+|r-\rho|)^s$
if the exponent $N$ on the right is first increased by $\lceil s\rceil$.
\end{lemma}

\begin{proof}
By homogeneity we can take the two angular norms at most one.
For $D_0\le1$ the difference of the two distances is bounded by
one. Integrate in polar coordinates about the center of the smaller
radius. The two Schwartz bounds give
$C_N\min(r,\rho)^{d-1}(1+|r-\rho|)^{-N}$, which suffices.

Write $D=D_0>1$, put the centers at $0$ and $De_1$ and set
$v=|x|$, $w=|x-De_1|$. The region of integration in $(v,w)$ is
the triangle region $|v-w|<D<v+w$. The first coordinate of $x$
and the length of its projection on $e_1^\perp$ are
\[
 x_1=\frac{v^2-w^2+D^2}{2D},\qquad
 h=\frac{\big[(v+w+D)(v+w-D)(D+v-w)(D+w-v)\big]^{1/2}}{2D}.
\]
The Jacobian is $|\partial(v,w)/\partial(x_1,h)|=Dh/(vw)$.
Writing $x=x_1e_1+h\vartheta$, we obtain
\[
 \dd x=(vw/D)h^{d-3}\dd v\dd w\dd\si_{S^{d-2}}(\vartheta).
\]
Put
\[
 \delta=\min(v+w-D,D+v-w,D+w-v).
\]
We have $h^2\lc(vw/D)\delta$. In fact the minimum is the gap
opposite the longest side. In the product for $4D^2 h^2$ the sum
of the three sides is at most three times the longest side and
the two other gaps are bounded by twice the two shorter sides,
respectively. It follows that the remaining kernel $A(v,w)$,
including the angular integral and Jacobian, satisfies
\Be\label{triangle}
 |\partial_v^j A(v,w)|\lc_{j}
   (vw/D)^s\,\delta^{(d-3)/2-j},\qquad 0\le j\le J .
\Ee
Here the angular functions are evaluated at
$(x_1e_1+h\vartheta)/v$ and $((x_1-D)e_1+h\vartheta)/w$.
To check the derivatives, each linear factor in the formula for
$h^2$ is at least $\delta$, and each of $v,w,D$ is at least
$\delta$. Derivatives of their powers cost at most $C_j\delta^{-j}$
relative to the original product. The transverse components
$h/v,h/w$ are at most one. For the longitudinal components use,
for example,
\[
 1-x_1/v=\frac{(w-v+D)(w+v-D)}{2Dv}.
\]
This expression is at most two. The analogous identity for the
other center follows by interchanging $v,w$. These formulas give
the asserted derivative estimates by the chain rule.

It remains to integrate $A(v,w)\phi(v-r)\overline{\phi(w-\rho)}$.
Let $H$ be the minimum of the absolute values of the three gaps
at $(r,\rho,D)$. In the triangle region
$\delta\le H+|v-r|+|w-\rho|$. Thus \eqref{triangle} with $j=0$
and the Schwartz estimates give the desired result if $H\le10$.
For $H>10$ the part where
$|v-r|+|w-\rho|\ge H/4$ is at most
$C_N(r\rho/D)^s H^{-N}$ by the same estimates. If the original
three lengths fail a triangle inequality there is no remaining
part. Otherwise $r,\rho,D\ge H$. Insert smooth cutoffs which
equal one for $|v-r|,|w-\rho|\le H/8$ and vanish for either
difference larger than $H/4$, treating the transition tails by
the preceding bound. On this rectangle $\delta\asymp H$,
$v\asymp r$, $w\asymp\rho$. Extend the cut off amplitude by zero
and subtract its Taylor polynomial in $v$ at $r$ of degree $J-1$.
Its integral against $\phi(v-r)$ on the line vanishes, because
$\wh\phi$ vanishes near zero. The integral of the remainder is
bounded by
$C_J (r\rho/D)^s H^{(d-3)/2-J}\int |t|^J|\phi(t)|\dd t$,
uniformly in $w$. Integrate $|\phi(w-\rho)|$ and choose
$J>N+(d-3)/2$. This proves \eqref{angular-gram}. The assertion
on the denominator follows from
$|r-\rho|\le D_0+|r\pm\rho\pm D_0|$.
\end{proof}

\subsection{A consequence of the estimates at large distances}
Keep the height $j$ and the density $u$ fixed. We allow the
dyadic parameter $U$ to be any number with $U\ge2u$. This
freedom will let us choose $U$ separately for each level of the
distribution function.

\begin{lemma}\label{lem:global-low}
Let $d\ge3$ and let $U\ge2u$ be dyadic.
Fix $N_1>100(d+1)$ in \eqref{angular-gram} and
let $J_1$ be an order large enough for this estimate with the
enlarged denominator. Suppose the amplitudes satisfy
$\sup_P\|a(P,\cdot)\|_{C^{J_1}}\le C_1 D^{J_1}$ for $D\ge1$.
Set $X=(UD)^B$, with $B$ a sufficiently large fixed integer
depending only on $d,J_1$. For dyadic $L\ge L_0$ with
$L_0\ge X^{B_1}$, where $B_1$ is sufficiently large, suppose
\Be\label{local-low}
 \sum_{\ell(Q)=X}
     \|\mathcal H_{Q\cap S_L}(\phi,a)\|_2^2\le A_* W_L
 \quad\text{with }A_*\ge1 .
\Ee
Here $D$ and $X$ are dyadic, and the amplitude may change with $L$.
Then
\Be\label{global-low}
 \left\|\sum_{L\ge L_0}\sum_{P\in S_L}
          a_P K_{P,a(P,\cdot)}\right\|_2^2
     \lc (A_*+C_1^2)\sum_{L\ge L_0}M_L .
\Ee
The constants $B,B_1$ are independent of the number of scales.
\end{lemma}

\begin{proof}
First fix $L$. Divide parameter space into cubes of side $X$.
The sum of the squared norms of their contributions is bounded
by $C(A_*+C_1^2)M_L$, by \eqref{flat-back} and \eqref{local-low}.
Indeed the squared error divided by $L^{2s}$ is at most
$C C_1^2 X^4 D^{2J_1}L^{-2}\sum_Q N_Q^2$, where
$\sum_Q N_Q^2\lc X^{d+1} W_L$ by packing. Increasing $B_1$
absorbs this factor. All pairs of cubes with grid index difference
at most two in sup norm can now be included by Cauchy--Schwarz,
since each cube has a bounded number of such partners.

For all other pairs the parameter distance is at least $X$. By
Lemma~\ref{lem:angular-gram} the common extra factor in taking
absolute values is at most $C C_1^2 D^{2J_1}$. We suppress this
factor until the end of the estimates. If $d\ge4$, the pairs at
distance comparable to $V$ with $X\le V\le20L$ cost at most
$Cu V^{1-s}M_L$, by \eqref{density} and the enlarged denominator
in \eqref{angular-gram}. For $V\asymp L$ we use a fixed number
of balls of radius $L$. Summing gives $Cu X^{1-s}M_L$.
Beyond $20L$ use the bound $CuL(V/L)^d$ following \eqref{density},
and the additional decay $V^{-N_1}$ of the sign sum.
The resulting series is bounded by $CuL^{-10}M_L$.

For $d=3$, the right side of \eqref{angular-gram}, after removing
the common factor, is bounded by a constant times the positive
kernel $K_1$ in \eqref{K}. Summing \eqref{farD} over dyadic
distances at least $X$ and using the tail bound in
Lemma~\ref{lem:tails} gives $CuX^{-1/40}\lgp(uX)^2 M_L$.
Since $X=(UD)^B$ and $2u\le U$, we can choose $B$ so large that
\[
 D^{2J_1}u\big(X^{-1/40}\lgp(uX)^2+X^{-1/2}\big)\lc1 .
\]
This proves the required estimate at a single scale for every
$d\ge3$.

For completeness consider the pairs at different radius scales.
Comparable scales have a bounded number of partners and need
only Cauchy--Schwarz. For $t\le L/100$ in dimension $d\ge4$,
the part where $||Y-z|-r|\le5t$ is bounded by
$Cu t^{1-s}M_L$ as in \eqref{elementary}, still omitting the
factor $C C_1^2D^{2J_1}$. In the region
$||Y-z|-r|\asymp V\ge5t$, $V\le12L$, there are at most
$Cu t(L/t)^{d-1}(V/t)$ smaller points for each larger point.
The enlarged denominator gives the bound $Ct^s V^{-N_1}$ per
entry. For center distances $V>10L$ we use
$Cut(V/t)^d$ points and $C(Lt/V)^s V^{-N_1}$ per entry.
The two geometric tails are also bounded by $Cu t^{1-s}M_L$.
Thus the coefficient after summation in $t\ge L_0$ is at most
$C u L_0^{1-s}$.

For $d=3$ take $L_0$ at least $T_0$ in \eqref{params} and use
the same finite coloring as in Section~\ref{sec:far}. Within one
group the noncomparable scales are covered by \eqref{close}.
The sum of the coefficients over all partners of a fixed scale is
$O(L_0^{-1/200})$, using $S^4\le L^{4/1000}$ and
$u\le L^{\beta_0/100}$. For distinct groups of the same color,
apply \eqref{all-later} with the sum restricted to scales
$L\ge L_0$. The sum over dyadic $t\ge L_0$ is bounded
by $C(L_0^{-c_*}+uL_0^{-16\beta_0})$ times the total weight.
Take $B_1$ sufficiently large that $L_0\ge T_0$ and all these
coefficients remain bounded after multiplication by $D^{2J_1}$.
Both requirements follow from $L_0\ge X^{B_1}$, after increasing
$B_1$, because all exponents just displayed are strictly negative
in $L_0$. The same choice covers the estimate in $d\ge4$.
In dimension three we finally add the fixed number of colors by
Cauchy--Schwarz. This proves \eqref{global-low}.
\end{proof}

\section{Proof of Theorem~\ref{thm:full}}\label{sec:full-proof}

\subsection{An estimate at one radius scale}
We first use \eqref{LS} to bound the sum at a single scale for
arbitrary coefficients on a separated set of parameters.

\begin{lemma}\label{lem:short}
Let $\mathcal P$ be a finite $1$-separated set
of parameters $(y,r)$ with $L\le r<2L$, $L\ge1$. Then
\Be\label{short}
 \left\|\sum_{P\in\mathcal P} a_P F_P^\chi\right\|_{p_0}
   \lc \lgp(L)^{2/q}
           \left(L^{d-1}\sum_{P\in\mathcal P}|a_P|^{p_0}\right)^{1/p_0}.
\Ee
\end{lemma}

\begin{proof}
By duality it suffices to bound the $\ell_q$ norm of the samples
of the adjoint acting on $g\in L_q$. Apply \eqref{bessel} and
expand the annular symbols in a Fourier series as in the proof
of Lemma~\ref{lem:wave-shell}. For each sign there are coefficients
bounded by $C_N(1+|n|)^{-N}$, uniformly in $r$, a factor bounded
by $CL^s$, and samples of
$\mathcal W_\pm(r)P_{\chi_0}g(y+x_n)$ for fixed translates $x_n$.
Here $\chi_0$ is a fixed enlarged annular cutoff. Multiply the wave
by $w_0(r/L)$, where $w_0$ is Schwartz with compact Fourier support
and $|w_0|\ge1$ on $[1,2]$. The product has Fourier support in a
fixed ball in $\R^{d+1}$. The sampling argument at the end of the
proof of Lemma~\ref{lem:masked} thus applies. Its $L_q$ norm is
at most
\[
 C L^{1/q}\lgp(L)^{2/q}\|g\|_q .
\]
Indeed, for $|r|\le2$ the wave with a smooth annular cutoff has
a uniformly integrable convolution kernel. On the positive and
negative dyadic time intervals with $|r|\asymp V\ge2$ use
\eqref{LS} times $C_N(1+V/L)^{-N}$. Summing the $q$th powers
gives the bound. Sum the Fourier series and use
$s+1/q=(d-1)/p_0$ to obtain \eqref{short}.
\end{proof}

\subsection{Distribution estimates}
Fix $j,u$ in the decomposition of Section~\ref{sec:density}. Put
$\Lambda=(2u)^{1/p_0}$ and consider
\[
 G=\sum_L\sum_{P\in S_L}a_P F_P^\chi,\qquad |a_P|\le1,\qquad
 M=\sum_L L^{d-1}W_L .
\]
We claim that for $0<\delta<1$ and all $\lambda>0$,
\Be\label{distribution}
 |\{x:|G(x)|\ge\lambda\}|
 \lc_\delta M
 \begin{cases}
 u^{-1+\delta}(1+\lambda^{-1}),&0<\lambda<\Lambda,\\
 \lambda^{-p_0(1-\delta)},&\lambda\ge\Lambda .
 \end{cases}
\Ee

For the first line, choose $0<\zeta<\delta/d$. Keep from
$F_P^\chi$ only the part where $||x-y|-r|\le u^\zeta$.
For each ball of radius $H$ in \eqref{covering-balls}, all such
pieces with parameters in its triple lie in a common shell of
thickness $O(H+u^\zeta)$ and outer radius $O(L+u^\zeta)$.
Since $1\le H\le L$, its volume is at most
$Cu^{d\zeta}L^{d-1}H$. By \eqref{covering-balls} the union of
these shells over all scales has measure at most
$Cu^{-1+d\zeta}M$. By \eqref{model} and the rapid decay of
$\phi$, the discarded tails have total $L_1$ norm at most
$C_{N,\zeta}u^{-N}M$ for every $N$. Chebyshev's inequality
outside the union proves the first line.

For $\lambda\ge\Lambda$, let $U$ be the least dyadic number
greater than or equal to $\lambda^{p_0}$. Then
\[
 2u\le\lambda^{p_0}\le U<2\lambda^{p_0},\qquad
 E=\lambda^{2-p_0}=(\lambda^{p_0})^{1/d}\le U^{1/d}.
\]
Thus $U$ is admissible in Lemma~\ref{lem:global-low} and
$1\le E\le U^4$ as required in Proposition~\ref{prop:iterate}.
We prove a bound of $C_\delta U^\delta\lambda^{-p_0}M$ at
this level. The choice of $U$ then gives the second line of
\eqref{distribution}.

Choose $0<\epsilon<\min(1/4,\delta/4)$ and take $k$ so large that
$4s(2/q)^k<\delta/4$. With \eqref{recursion} we have
\Be\label{last-mass}
 m_k^*\le U^{\delta/4} E^{-s}.
\Ee
Take $B,B_1$ as in Lemma~\ref{lem:global-low} and form the scales
\eqref{scales} with this $B$. Choose a dyadic $L_0$ equal to a
sufficiently large fixed power of $U$ so that
\Be\label{L0}
 L_0\ge X_k^{B_1},\qquad
 L_0\ge C_d Z_k^3,\qquad
 Z_k^2 D_k/L_0\le U^{-10(d+1)} .
\Ee
This is possible since $k$ is fixed in terms of $d,\delta$.
In particular $\lgp(L_0)\lc_{d,\delta}\lgp(U)$.

The sum over $L<L_0$ has $p_0$th power of its $L_{p_0}$ norm
bounded by $C_\delta\lgp(U)^{C_d}M$, by Lemma~\ref{lem:short}
and H\"older's inequality over the $O_\delta(\lgp(U))$ scales.
Chebyshev's inequality gives the required bound for this sum.
For $L\ge L_0$, \eqref{model} allows us to replace each $F_P^\chi$
by $\phi(|x-y|-r)$ with total $L_1$ error at most $CL_0^{-1}M$.
We estimate the resulting sum.

Apply Proposition~\ref{prop:iterate} to $\mathcal P_0=S_L$
separately for each $L\ge L_0$, with the same scales and $E$.
The following identity holds for each $P$ and each $\omega$,
\[
 1=b_k(P,\omega)+
     \sum_{i=1}^k (b_{i-1}(P,\omega)-b_i(P,\omega)).
\]
Evaluate the angular variable at $(x-y)/|x-y|$ in the summand
for $P=(y,r)$. Denote by $G_{\rm h}$ the term with $b_k$ summed
over the large scales, and by $G_i$ the term with $b_{i-1}-b_i$.
All these functions are evaluated on the original spheres.

For $G_{\rm h}$ sum \eqref{flat-back} with $j=1$ over cubes of
side $Z_k$ at each scale. The bound on first angular derivatives
is $C_k D_k$. By \eqref{ite-one}, \eqref{last-mass} and
\eqref{L0}, and since $\# S_L\le W_L$, this gives
\Be\label{final-L1}
 \|G_{\rm h}\|_1\lc_\delta
 \left(\lgp(U)^{C_k}U^{\delta/4}E^{-s}
                         +U^{-10(d+1)}\right) M .
\Ee
For $G_i$ we have the $C^{J_1}$ bound $C_k D_i^{J_1}$. With
$X=X_i$ and $D=D_i$, \eqref{ite-two} gives precisely the
hypothesis \eqref{local-low} with
$A_*=C_\delta U^\epsilon\lgp(U)^{C_k}E$.
Apply Lemma~\ref{lem:global-low} to each $G_i$ and add the $k$
terms by Cauchy--Schwarz. We obtain
\Be\label{final-L2}
 \left\|\sum_{i=1}^k G_i\right\|_2^2\lc_\delta
           U^\epsilon\lgp(U)^{C_k} E M .
\Ee
There is no dependence on the largest radius in either bound.
The estimates are compatible because
\[
 \lambda^{-1}E^{-s}=\lambda^{-p_0},
 \qquad \lambda^{-2}E=\lambda^{-p_0}.
\]
In the first equality we used $s(2-p_0)=p_0-1$.
By \eqref{L0}, both $L_0^{-1}$ and $U^{-10(d+1)}$ are at most
$\lambda^{1-p_0}$. Apply Chebyshev's inequality to the two
terms in \eqref{final-L1} and \eqref{final-L2} and to the
approximation error, allowing a fixed fraction of $\lambda$ for
each contribution. Including the sum over $L<L_0$ and absorbing
the fixed powers of $\lgp(U)$ into $C_\delta U^{\delta/2}$ gives
\[
 |\{x:|G(x)|\ge\lambda\}|
 \lc_\delta U^\delta\lambda^{-p_0}M
 \lc_\delta \lambda^{-p_0(1-\delta)}M .
\]
This proves \eqref{distribution}.

\subsection{Summation over coefficient sizes and densities}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:full}]
Fix $1<p<p_0$ and choose $0<\delta<1-p/p_0$. Write
$p_1=p_0(1-\delta)$, so that $p_1>p$. Let $c_{y,r}$ satisfy
$|c_{y,r}|\le |g(y)h(r)|$. We keep the height classes defined
by $|g(y)h(r)|$. For each $j,u$ let $G_{j,u}$ denote the sum
$G$ with $a_P=2^{-j-1}c_{y,r}$ for $P=(y,r)\in S_{L,j,u}$.
Then $|a_P|\le1$. Put
\[
 V_j=\Lambda^{-1}G_{j,u},\qquad
 V_{j,n}=V_j\one_{\{2^n\le|V_j|<2^{n+1}\}},\qquad n\in\Z .
\]
Applying \eqref{distribution} at $\lambda=2^n\Lambda$ gives
\[
 |\{V_{j,n}\ne0\}|
 \lc_\delta u^{-1+\delta}M_j^{\rm tot}\,c_n,\qquad
 c_n=\begin{cases}
        2^{-n},& n<0,\\
        2^{-p_1n},& n\ge0 .
      \end{cases}
\]
Here we used $\Lambda^{-p_1}=(2u)^{-1+\delta}$ for $n\ge0$.

At fixed $x,n$ let $j_0$ be the largest $j$ for which
$V_{j,n}(x)\ne0$, if there is one. Then
$\sum_j2^j|V_{j,n}(x)|\le4\cdot 2^{j_0+n}$. Raising this
inequality to the $p$th power and integrating over the sets on
which each $j$ is the largest such index gives
\[
 \left\|\sum_j2^j V_{j,n}\right\|_p
 \lc_{p,\delta}2^n c_n^{1/p}
       \left(u^{-1+\delta}\sum_j2^{jp}M_j^{\rm tot}\right)^{1/p}.
\]
The sum of $2^n c_n^{1/p}$ over $n\in\Z$ is finite since
$1<p<p_1$. Multiplying by $\Lambda$ yields
\[
 \left\|\sum_j2^j G_{j,u}\right\|_p
 \lc_{p,\delta}u^{1/p_0-(1-\delta)/p}
       \left(\sum_j2^{jp}M_j^{\rm tot}\right)^{1/p}.
\]
The exponent of $u$ is negative by the choice of $\delta$.
Since $\sum_{y,r}c_{y,r}F_{(y,r)}^\chi=2\sum_u\sum_j2^jG_{j,u}$,
summing over dyadic $u$ and applying \eqref{height-count} proves
the estimate for these coefficients. Taking $c_{y,r}=g(y)h(r)$
gives \eqref{discrete}. The reduction in
Section~\ref{sec:sampling} now gives \eqref{full} and hence
Theorem~A.
\end{proof}

The dimension condition in this argument enters at a definite
place. In \eqref{osc} the decay exponent is $(d-1)/2$.
The density in the rescaled coordinates gives a row sum of the
powers $H^{1-(d-1)/2}$. In dimension two this procedure incurs a
positive power of the largest scale. Thus the proof of
Theorem~\ref{thm:full} does not extend to arbitrary measures on
$\R^2$ with finite cell norm.

\section{A sufficient condition in terms of the kernel on shells}\label{sec:dense}

We give a sufficient condition for \eqref{aim} that uses the
local smoothing estimate \eqref{LS} and applies in every dimension
$d\ge2$. For $1<p<\pc$ and a radial function $H$ put
$H_{<1}=H\one_{\{|x|<1\}}$ and write
$H[R]=H\one_{\{R\le|x|<2R\}}$. Define
\Be\label{shell-norm}
 \AB_p(H)=\left(\|H_{<1}\|_p^p+
  \sum_{\substack{R\ge1\\R\ {\rm dyadic}}}
  \left[R^{d(1/p-1/\pc)}\|H[R]\|_{\pc}\right]^p\right)^{1/p}.
\Ee

\begin{theorem}\label{thm:dense}
Let $d\ge2$, $1<p<\pc$ and let $H$ be radial with
$\AB_p(H)<\infty$. Then
\Be\label{dense-kernel}
 \|\BB(H,f)\|_p\lc_{p,d,\chi}\AB_p(H)\|f\|_p .
\Ee
The same bound holds for a complex measure $\mu$ in place of $f$,
with $\|\mu\|_{\cell,p}$ on the right.
\end{theorem}

For $d\ge3$ this also follows from Theorem~\ref{thm:full},
since H\"older's inequality on each shell gives
$\|H\|_p\lc\AB_p(H)$. The proof below includes $d=2$.

For example, \eqref{dense-kernel} gives \eqref{aim}, with a
constant depending also on $C$, if
\[
 \left(\frac{1}{|E_R|}\int_{E_R}|K|^{\pc}\right)^{1/\pc}
 \le C\left(\frac{1}{|E_R|}\int_{E_R}|K|^p\right)^{1/p},
 \qquad E_R=\{R\le |x|<2R\},
\]
uniformly for dyadic $R\ge1$. This is a restriction on the
concentration of the kernel within each shell. By H\"older's
inequality a sufficient condition for $\AB_p(H)<\infty$ is
\Be\label{L2-shell}
 \|H_{<1}\|_p^p+\sum_{R\ge1,\ R\ {\rm dyadic}}
      R^{d(1-p/2)}\|H[R]\|_2^p<\infty .
\Ee
The ratio of $\AB_p(H)$ to $\|H\|_p$ can be arbitrarily large.
Indeed, a function of constant nonzero modulus on
$R\le |x|\le R+1$ and zero elsewhere has
$\AB_p(H)/\|H\|_p\asymp R^{1/p-1/\pc}$ for dyadic $R\ge2$.

There are two steps in the proof. We first replace the dependence
on the size of a shell in \eqref{wave-shell} by a bound depending
only on the number of centers. We then prove a summation lemma
for nested cubes which makes it possible to use the $\ell_p$ sum
in \eqref{shell-norm}.

\begin{lemma}\label{lem:finite-centers}
For every $1\le r<\pc$ and every finite
$1$-separated set $\Y\subset\R^d$ we have
\Be\label{finite}
 \left\|\sum_{y\in\Y}a_y(P_\chi H)(\cdot-y)\right\|_{\pc}
 \lc_r\|H\|_{\pc}\left(\sum_y|a_y|^r\right)^{1/r}
\Ee
for every radial $H\in L_{\pc}(\R^d)$. The constant is independent
of the diameter and cardinality of $\Y$.
\end{lemma}

\begin{proof}
We may suppose that $\chi$ is radial. For a general cutoff first
apply the radial result with a larger smooth radial cutoff equal
to one on $\supp\chi$ and then apply $P_\chi$. Write $k=\check\chi$
and $n=\#\Y$. We assume $n\ge2$, the other case being immediate.

\medskip
\noindent{\it Step 1. Centers in a ball.}
Suppose that $\Y$ is contained in a ball of radius $D\ge2$.
We prove
\Be\label{diameter}
 \left\|\sum_y a_y(k*H)(\cdot-y)\right\|_{\pc}
 \lc \lgp(D)^{3/\qc}\|H\|_{\pc}\|a\|_{\ell_{\pc}} .
\Ee
Translate the centers so that $|y|\le D$. By packing $n\lc D^d$.
Set $R_*=(100D)^{4d+10}$. For $H$ supported in $|x|<2R_*$
the result follows from \eqref{wave-shell} on $O_d(\lgp(D))$
shells, H\"older's inequality in the shells and Young's inequality
on $|x|<1$. To apply \eqref{wave-shell}, choose a Schwartz
function $\psi_0$ whose Fourier transform is one on $\supp\chi$.
Then $\|\sum_y a_y\psi_0(\cdot-y)\|_{\pc}\lc\|a\|_{\ell_{\pc}}$.
Indeed, separation gives $\sup_x\sum_y|\psi_0(x-y)|\lc1$,
so this follows by H\"older's inequality and integration. Since
$k*\psi_0=k$, replacing each point mass $\delta_y$ by
$\psi_0(\cdot-y)$ leaves the sum in \eqref{diameter} unchanged.

We give the details for large radii, since a factor depending
logarithmically on the radius would be insufficient here.
Let $k_D(v)=k(v)\vartheta(v/D)$, where $\vartheta$ is a smooth
radial cutoff equal to one on $|v|\le1$ and zero on $|v|>2$.
The difference $k-k_D$ has $L_1$ norm at most $C_N D^{-N}$.
For this difference Young's inequality gives the bound
$C_ND^{-N}\|a\|_{\ell_1}\|H\|_{\pc}$, which is admissible by
$n\lc D^d$. It remains to treat $k_D$ and the part of $H$ with
$|x|\ge R_*$. Divide this part into intervals of radii of length
$D$. If $b\ge R_*$ is the left endpoint of one interval, write its
piece as $H_b(x)=h(|x|-b)$ with $h$ supported in $[0,D]$.
The corresponding sum of translates of $k_D*H_b$ is supported
on $||x|-b|\le4D$. These enlarged shells have bounded overlap.
It suffices to prove the bound on each of them separately.

In the coordinates $x=(b+s_0)\theta$, $|s_0|\le4D$ and
$\theta\in S^{d-1}$, put
\[
 V_{b,y}(s_0,\theta)=(k_D*H_b)((b+s_0)\theta-y).
\]
Write $y=y_\parallel\theta+y_\perp$ and
$v=z\theta+v_\perp$ with $v_\perp\perp\theta$. Define the
expression independent of $b$
\[
 V_{\infty,y}(s_0,\theta)=
 \int_0^D h(t)\int_{\theta^\perp}
   k_D((s_0-y_\parallel-t)\theta+v_\perp)\dd v_\perp\dd t .
\]
We claim, with the norm in $\dd s_0\dd\si(\theta)$ on this strip,
\Be\label{flat}
 \|V_{b,y}-V_{\infty,y}\|_{\pc}
       \lc D^{d+2} b^{-1}\|h\|_{L_{\pc}([0,D])}.
\Ee
In the defining convolution change $z$ to
$t=|(b+s_0)\theta-y-v|-b$. On $|v|\le2D$ we are on the positive
branch of the square root. The inverse substitution and its
absolute Jacobian are
\[
 \begin{split}
 z&=b+s_0-y_\parallel-\sqrt{(b+t)^2-|y_\perp+v_\perp|^2}
       =s_0-y_\parallel-t+O(D^2/b),\\
 |dz/dt|&=(b+t)\big((b+t)^2-|y_\perp+v_\perp|^2\big)^{-1/2}
          =1+O(D^2/b^2).
 \end{split}
\]
We may integrate over $|v_\perp|\le2D$, $0\le t\le D$ because
$k_D$ vanishes outside the indicated support. Both $k_D$ and its
first derivatives are bounded independently of $D$. The mean
value theorem bounds the pointwise error by
$C D^{d+1}b^{-1}\|h\|_1$. Taking the norm on a strip of length
$8D$ and applying H\"older to $h$ proves \eqref{flat}. In
particular no regularity of $h$ is required.

Apply the already proved estimate at $b=R_*$ to the kernel with
this same $h$ translated to the interval $[R_*,R_*+D]$.
The cutoff $k_D$ is allowed by the preceding tail bound.
The polar volume element is comparable to
$R_*^{d-1}\dd s_0\dd\si$ on the strip. Dividing the resulting
estimate by $R_*^{(d-1)/\pc}$ and using \eqref{flat} gives
\[
 \left\|\sum_y a_y V_{\infty,y}\right\|_{\pc}
 \lc\lgp(D)^{3/\qc}\|a\|_{\ell_{\pc}}\|h\|_{\pc},
\]
since $D^{d+2}R_*^{-1}n^{1/\qc}\lc1$. Use \eqref{flat} again
at the original $b$, and multiply by $b^{(d-1)/\pc}$. This
proves \eqref{diameter} on one interval. We can sum over $b$
since the intervals $[b,b+D)$ are disjoint and the enlarged
shells have bounded overlap.

\medskip
\noindent{\it Step 2. Separated balls.}
For $0<\delta<1/10$ let $U_\delta$ be a smooth probability average
of rotations within $C_d\delta$ of the identity. We choose it so
that its kernel on the unit sphere, in Fourier variables, is a
smooth function $k_\delta(\omega,\omega')$ satisfying
\Be\label{rotation}
 \|k_\delta\|_{C^1(S^{d-1}\times S^{d-1})}\le C_d\delta^{-C_d}.
\Ee
Here and below a $C^1$ norm may be taken in any fixed finite system
of smooth charts. For a direct construction let $A$ range over
the real skew symmetric matrices and average $v(\exp(A)x)$
against $\delta^{-m}\varphi(A/\delta)\dd A$, where
$m=d(d-1)/2$ and $\varphi$ is a nonnegative smooth probability
density supported in a small ball about zero. At $A=0$ the map
$A\mapsto\exp(A)\omega$ has derivative $A\mapsto A\omega$ onto
$\omega^\perp$. For each $\omega$ choose $d-1$ coordinates of $A$
giving an invertible minor in a sphere chart. By continuity the
minor stays bounded away from zero on a neighborhood of $\omega$
for all $A$ in a sufficiently small ball. Use finitely many such
neighborhoods and change these $d-1$ coordinates to $\omega'$
there. The inverse maps and their first two derivatives are bounded
on smaller neighborhoods by the inverse function theorem and
compactness. Integrating the remaining coordinates gives
\eqref{rotation}, since one derivative of the density costs at
most $C\delta^{-m-1}$. The same construction works in Fourier
variables because the Fourier transform commutes with rotations.

Let $P_0$ be a smooth radial annular multiplier equal to one on
$\supp\chi$. Write $\tau_b v=v(\cdot-b)$ and
$T_b=\tau_b P_0 U_\delta\tau_{-b}$. We have
\Be\label{cross-rot}
 \|T_b^*T_{b'}\|_{L_2\to L_2}
        \lc \delta^{-C_d}(1+|b-b'|)^{-1/4}.
\Ee
Indeed, by Plancherel's theorem in polar coordinates this is an
estimate on a fixed compact set of radii $\rho$ away from zero.
Apart from factors of modulus at most a constant, the angular
kernel is
\[
 \int_{S^{d-1}}e^{2\pi i\rho\inn{b-b'}{\omega}}
 \overline{k_\delta(\omega,\omega_1)}
                 k_\delta(\omega,\omega_2)\dd\si(\omega).
\]
For $R=|b-b'|\ge2$ remove caps of radius $2R^{-1/4}$ about the
two critical points by smooth cutoffs. Their area is
$O(R^{-(d-1)/4})$. On the remainder the tangential gradient of
$\Phi(\omega)=\inn{(b-b')/R}{\omega}$ has size at least $cR^{-1/4}$.
Integrate once by parts with the vector field
$\nabla_S\Phi/(2\pi i\rho R|\nabla_S\Phi|^2)$. Its size is
$O(R^{-3/4})$, its divergence is $O(R^{-1/2})$, and the cutoff
derivative is $O(R^{1/4})$. In view of \eqref{rotation} the
integral is at most $C\delta^{-C_d}R^{-1/4}$. For bounded $R$
the trivial bound suffices. The sphere has finite measure, so the
kernel bound proves \eqref{cross-rot}.

Consider now at most $n$ balls with centers $b$ and radii $2D$.
Assume the distances of distinct centers are at least $(100nD)^K$
for a sufficiently large constant $K=K(d,\chi)$. Take
$\delta=(100nD)^{-4}$. Choosing $K$ large enough, \eqref{cross-rot}
gives a bound $C/n$ for distinct centers. For the diagonal use the
uniform $L_2$ bound on $T_b$. Expansion of the square and the
inequality $(\sum_b\|v_b\|_2)^2\le n\sum_b\|v_b\|_2^2$ give
\[
 \left\|\sum_b T_b v_b\right\|_2^2\lc\sum_b\|v_b\|_2^2.
\]
Each $T_b$ is bounded on $L_1$ by the $L_1$ norm of the kernel of
$P_0$. Interpolation of this linear synthesis map on the disjoint
union of copies of $\R^d$ gives
\Be\label{synth}
 \left\|\sum_b T_b v_b\right\|_{\pc}
 \lc\left(\sum_b\|v_b\|_{\pc}^{\pc}\right)^{1/\pc}.
\Ee

Let $v_b$ be the sum on the left of \eqref{diameter} over the
points assigned to the ball at $b$. The function $k*H$ is radial.
Rotating around $b$ moves each of its centers by at most
$C\delta D$. Since $P_0 v_b=v_b$ and
$\|\nabla k*H\|_{\pc}\le\|\nabla k\|_1\|H\|_{\pc}$, the fundamental
theorem of calculus gives
\[
 \sum_b\|v_b-T_bv_b\|_{\pc}
 \lc\delta D\|H\|_{\pc}\|a\|_{\ell_1}
 \lc\|H\|_{\pc}\|a\|_{\ell_{\pc}} .
\]
Apply \eqref{diameter} in the individual balls and then
\eqref{synth}. We have thus proved \eqref{diameter}, with a
constant independent of the number of balls, for centers assigned
to any such separated family.

\medskip
\noindent{\it Step 3. Removing the diameter.}
We show for every $\eps>0$ that
\Be\label{number}
 \left\|\sum_{y\in\Y}a_y(k*H)(\cdot-y)\right\|_{\pc}
 \lc_\eps n^\eps\|H\|_{\pc}\|a\|_{\ell_{\pc}} .
\Ee
Choose a large integer $m$ and put $D_1=2$,
$D_{i+1}=10(100nD_i)^K$ for $1\le i\le m$. For each $y\in\Y$
there is an $i\le m$ for which
\[
 \#(\Y\cap B(y,D_{i+1}))\le n^{1/m}\#(\Y\cap B(y,D_i)).
\]
Indeed the product of the successive ratios is at most $n$.
Assign $y$ to one such $i$. For the points assigned to $i$ choose
a maximal set of anchors at pairwise distance greater than $2D_i$.
Assign each point to an anchor within $2D_i$.

Join two anchors whose distance is less than $D_{i+1}/10$.
This graph is colorable with at most $1+\lfloor n^{1/m}\rfloor$
colors. To see this, in any nonempty induced subgraph take an
anchor $b$ minimizing $\#(\Y\cap B(b,D_i))$ among its vertices.
The balls of radius $D_i$ about its neighbors in this subgraph are
disjoint, are contained in $B(b,D_{i+1})$, and contain at least
as many points of $\Y$ as $B(b,D_i)$. Thus its degree is at most
$n^{1/m}$. Remove this vertex and color in reverse order of removal.
The centers of a given color now satisfy the separation requirement
of Step 2.

There are at most $2mn^{1/m}$ families, and
$\lgp(D_i)\le C_{m,K}\lgp(n)$ by the recursion. Applying Step 2
and H\"older's inequality over the families gives a constant at
most $C_m n^{1/(m\qc)}\lgp(n)^{3/\qc}$. Choose $m$ so large
that $1/(m\qc)<\eps/2$ and absorb the logarithm into $C_\eps n^{\eps/2}$.
This proves \eqref{number}.

Finally list the coefficients in decreasing order of modulus
and group the ranks $2^j,\ldots,2^{j+1}-1$. Each such group has
$\ell_{\pc}$ norm at most
$2^{j(1/\pc-1/r)}\|a\|_{\ell_r}$. Use \eqref{number} on each
group with $0<\eps<1/r-1/\pc$ and sum the geometric series.
This proves \eqref{finite}.
\end{proof}

\subsection{A summation lemma for dyadic cubes}
In order to keep the $\ell_p$ norm of the shell contributions, we
use the strict inequality $p<r$ in the next lemma. A direct use of
H\"older's inequality at each fixed scale would give the supremum
in the scale variable in place of the required $\ell_{p'}$ norm.

\begin{lemma}\label{lem:tree}
Let $1<p<r<2$, let $a_\nu\ge0$ for $\nu\in\Z^d$ and let
$G\ge0$ belong to $L_{p'}(\R^d)$. For a dyadic cube $Q$ of side
$\ell(Q)\ge1$ put
\[
 A_Q=\left(\sum_{C_\nu\subset Q} a_\nu^r\right)^{1/r},
 \qquad G_Q=\operatorname*{ess\,inf}_{x\in Q}G(x).
\]
Then
\Be\label{tree}
 \left(\sum_{R=1,2,4,\ldots}
 \left[\sum_{\ell(Q)=R} A_Q |Q|^{1/p'}G_Q\right]^{p'}\right)^{1/p'}
 \lc_{p,r} \|a\|_{\ell_p}\|G\|_{p'} .
\Ee
\end{lemma}

\begin{proof}
It suffices to take finitely many scales, finitely supported $a$
and both norms on the right equal to one. Put
\[
 \mu_\nu=a_\nu^p,\qquad
 \mu(Q)=\sum_{C_\nu\subset Q}\mu_\nu,\qquad
 \lambda(Q)=\int_Q G^{p'}\dd x,\qquad
 \eta_Q=\frac{|Q|G_Q^{p'}}{\lambda(Q)} .
\]
We discard cubes on which $\mu(Q)\lambda(Q)=0$. Thus $0\le\eta_Q\le1$.
For dyadic $t>0$ let $\Q_t$ be the cubes under consideration
satisfying $t\mu(Q)\le\lambda(Q)<2t\mu(Q)$. Write
\[
 B_Q=\sum_{C_\nu\subset Q}(\mu_\nu/\mu(Q))^{r/p}\le1 .
\]
For a fixed side $R$, the sum of $\mu(Q)$ over $Q\in\Q_t$ of
this side is at most $m_t=\min(1,t^{-1})$. Hence
\begin{align*}
 \left[\sum_{\substack{Q\in\Q_t\\\ell(Q)=R}}
             A_Q |Q|^{1/p'}G_Q\right]^{p'}
 &\le 2t\left[\sum_{\substack{Q\in\Q_t\\\ell(Q)=R}}
               \mu(Q) B_Q^{1/r}\eta_Q^{1/p'}\right]^{p'}\\
 &\le 2t\,m_t^{p'-1}
       \sum_{\substack{Q\in\Q_t\\\ell(Q)=R}}\mu(Q)B_Q\eta_Q .
\end{align*}
We used H\"older's inequality with weights $\mu(Q)$ and the
inequality $B_Q^{p'/r}\le B_Q$, since $p'>2>r$.

Let $Q_0$ be a maximal cube of $\Q_t$. We claim that
\Be\label{tree-mass}
 \sum_{\substack{Q\in\Q_t\\Q\subseteq Q_0}}\mu(Q)B_Q\eta_Q
                         \lc_{p,r}\mu(Q_0).
\Ee
Expanding $B_Q$ and interchanging the sums reduces this to bounding,
for a fixed $\nu$ with $\mu_\nu>0$, the sum
\[
 \sum_{\substack{Q\in\Q_t\\C_\nu\subseteq Q\subseteq Q_0}}
       \left(\frac{\mu_\nu}{\mu(Q)}\right)^{r/p-1}\eta_Q .
\]
The cubes in this sum are nested. Group them according to
$2^j\mu_\nu\le\mu(Q)<2^{j+1}\mu_\nu$, $j\ge0$. In one group the
values of $\lambda(Q)$ lie between $t2^j\mu_\nu$ and
$4t2^j\mu_\nu$. For each cube remove the next smaller cube of
the group, removing nothing from the smallest. The remaining
sets are disjoint and each has measure at least $|Q|/2$. Thus
\[
 \sum_{\text{one group}} |Q|G_Q^{p'}
       \le2\lambda(Q_{\max})\le8t2^j\mu_\nu ,
\]
where $Q_{\max}$ is the largest cube of this group. It follows that
the sum of $\eta_Q$ in the group is at most eight. The sum over
$j$ converges because $r/p-1>0$. This proves \eqref{tree-mass}
after multiplication by $\mu_\nu$ and summation in $\nu$.

The maximal cubes of $\Q_t$ are disjoint, so their total $\mu$
mass is at most $m_t$. Summing in $R$ and using \eqref{tree-mass}
now bounds the $\ell_{p'}$ norm for $\Q_t$ by $C t^{1/p'}m_t$.
These bounds are summable both for dyadic $t\le1$ and for
dyadic $t>1$. Minkowski's inequality and monotone convergence
complete the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense}]
Take $p<r<\pc$ and write $a_\nu=|\mu|(C_\nu)$. We can first assume
that only finitely many cells and dyadic shells are involved. The cell
sampling argument in Section~\ref{sec:sampling}, this time applied to
\eqref{finite} with coefficient norm $\ell_r$, gives, for every
dyadic cube $Q$ of side $R\ge1$,
\Be\label{local-cell}
 \|(P_\chi H[R])*(\mu|_Q)\|_{\pc}
                    \lc_r \|H[R]\|_{\pc} A_Q.
\Ee
Let $g\in L_{p'}$ be a dual function. Define the uncentered maximal
operator over cubes by
\[
 \mathcal M v(x)=\sup_{Q\ni x}\frac1{|Q|}\int_Q|v(y)|\dd y,
 \qquad G=(\mathcal M(|g|^{\qc}))^{1/\qc}.
\]
Then $\|G\|_{p'}\lc_p\|g\|_{p'}$ because $p'/\qc>1$.
For clarity, the maximal inequality follows by selecting disjoint
cubes in decreasing order of size from a finite covering of any
compact subset of $\{\mathcal M v>\lambda\}$ by cubes with averages
larger than $\lambda$. The triples cover the subset, giving
$|\{\mathcal M v>\lambda\}|\le3^d\|v\|_1/\lambda$ by approximation.
The cubes may be slightly enlarged to cover by interiors.
Apply this estimate to $v\one_{\{|v|>\lambda/2\}}$ at level
$\lambda/2$, multiply by $q\lambda^{q-1}$ and integrate in
$\lambda$. Interchanging the integrals gives the strong estimate
for $q>1$.

Write $Q^*$ for the concentric cube of side $20R$. On $Q^*$,
H\"older's inequality with \eqref{local-cell} bounds the pairing
of this piece with $g$ by
\begin{align*}
 C\|H[R]\|_{\pc} A_Q |Q|^{1/\qc}G_Q
 &= C\left[R^{d(1/p-1/\pc)}\|H[R]\|_{\pc}\right]
                    A_Q |Q|^{1/p'}G_Q .
\end{align*}
Here the average of $|g|^{\qc}$ on $Q^*$ is bounded by
$G(x)^{\qc}$ for every $x\in Q$. Sum first in $Q$ of side $R$,
and then apply H\"older's inequality in $R$ and
Lemma~\ref{lem:tree}. The result is at most
$C\AB_p(H)\|\mu\|_{\cell,p}\|g\|_{p'}$.

We verify the tail away from $Q^*$. If $x\notin Q^*$, $y\in Q$
and $|z|<2R$, then $|x-y-z|\ge 6R$. Thus the absolute value of
the sum of the discarded terms of scale $R$ is bounded by
\[
 |H[R]|*\big((|\check\chi|\one_{\{|\cdot|\ge6R\}})*|\mu|\big)(x).
\]
For every $N$ the inner convolution has $L_p$ norm at most
$C_N R^{-N}\|\mu\|_{\cell,p}$. Indeed, on the cell $C_\lambda$
it is bounded by
$C_N R^{-N}\sum_\nu(1+|\lambda-\nu|)^{-d-1}a_\nu$ by rapid
decay. Use the discrete Young inequality. Since
$\|H[R]\|_1\lc R^{d/\qc}\|H[R]\|_{\pc}$, taking $N>2d$ and
summing gives the desired bound. On $|x|<1$ in the kernel use
$\|H_{<1}\|_1\lc\|H_{<1}\|_p$ and the same cell estimate for
$\check\chi*|\mu|$ without the tail restriction. This completes
the proof by duality and approximation.
\end{proof}

\subsection*{Acknowledgement}
During the preparation of the manuscript,
the author used ChatGPT for assistance. The author takes responsibility for the mathematical arguments and the final content of the paper.

\end{document}